\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}

\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{theorem}[thm]{Theorem}
\newtheorem{proposition}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{corollary}[thm]{Corollary}

\theoremstyle{definition}

\newtheorem{hyp}[thm]{Hypothesis}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\R}{\mathbb R}
\newcommand{\M}{\mathrm{M}}
\newcommand{\syn}{\mathrm{syn}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\rig}{\mathrm{rig}}
\newcommand{\HK}{\mathrm{HK}}
\newcommand{\Gm}{{\mathbb G_m}}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathcal E}
\newcommand{\Gg}{\mathcal G}
\newcommand{\RR}{\mathcal R}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\AX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Fil}{Fil}

\DeclareMathOperator{\ord}{ord}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Syntomic regulators of the three-banana pencil on the singular fibre and its smoothings},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Three-banana regulators and smoothings]{Syntomic regulators of the three-banana pencil on the singular fibre and its smoothings}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
The torus symbol of the equal-mass three-banana pencil vanishes on each component at zero momentum. Its motivic gluing class on a proper singular model is fourteen times the weight-three zeta element of the ground field. In the amplitude normalization its rigid syntomic Frobenius coordinate is \(7L_p(3,\omega_{\rm T}^{-2})\) for every \(p\ge5\). We extend the symbol across a split semistable modification. On smooth fibres with parameter the negative square of a uniformizer the regulator has zero monodromy coordinate, yet differs from the class induced by the central incidence complex. A double residue detects the difference as a primitive of the Domb period and determines its exact valuation. Its exponential has an integral product expansion and recovers the smoothing parameter from this coordinate. The alternating lift lies in a three-dimensional summand. On the common smooth modular base a correspondence identifies its arithmetic syntomic regulator with an Eisenstein regulator. Restriction to the tube of the central fibre gives all three de Rham coordinates and a logarithmic limit. We derive a two-term estimate for the companion error from the physical threshold. At level eight we express two finite sums as motivic residues of Eisenstein classes and detect their determinant by a ring class Artin symbol. Under explicit height estimates the limiting cokernel belongs to the integral endomorphism lattice of a modular motive.
\end{abstract}
\maketitle

\section{The singular symbol and the two constants}\label{intro}
Let \(R=\Z[1/6]\). In \(\Gm^3_R\) put
\[
 A=1-x-y-z,\qquad B=1-x^{-1}-y^{-1}-z^{-1}.
\]
The pencil \(AB=t\) is the equal-mass three-banana pencil after a sign change of the torus coordinates. Write \(U=U_1\cup U_2\) for its fibre at zero, with \(U_1=(A=0)\) and \(U_2=(B=0)\). The class under study is the product
\[
 \xi=\{x,y,z\}\in H^3_{\M}(U,\Q(3)).
\]
We use rational Beilinson motivic cohomology, including on reducible schemes. Each of the two restrictions of \(\xi\) vanishes. The information is in the gluing along \(C=U_1\cap U_2\).

Let \(\zeta_{\M}(3)\in H^1_{\M}(R,\Q(3))\) be the unique element with real Beilinson regulator \(\zeta(3)\), in the convention \(\C/\R(3)\simeq\R\) given by real part. Existence and uniqueness follow from the field calculation recalled in Section~\ref{field}. The three lines of \(C\) meet in a triangle. We orient its circuit by successively following \(x=1,z=1,y=1\), starting at \((1,1,-1)\). Write \(\partial\) for the two connecting maps from the oriented graph to the intersection and then to the union, with signs specified in Section~\ref{descent}.

\begin{theorem}\label{main}
The proper zero fibre \(Y\) of the toric model in Section~\ref{geometry} has a unique class \(\bar\xi\) restricting to \(\xi\). One has
\[
 H^3_{\M}(Y,\Q(3))=\partial H^1_{\M}(R,\Q(3)),\qquad
 \bar\xi=14\,\partial\zeta_{\M}(3).
\]
For a prime \(p\ge5\) put \(L_3=L_p(3,\omega_{\rm T}^{-2})\), with \(\omega_{\rm T}\) the Teichmüller character. Over \(\Zp\) the rigid syntomic class lies in the kernel of restriction to the two components. This kernel is a copy of \(H^1_{\syn}(\Zp,3)\). Its scalar in the logarithmic coordinate is \(14L_3/(1-p^{-3})\), and in the Frobenius coordinate it is \(14L_3\).
\end{theorem}

Bloch, Kerr and Vanhove's proof of \cite[Theorem~7.2.1]{BKV} already gives the unscaled real pairing \(14\zeta(3)\). The iterated residue \(1/2\) gives the known amplitude \(7\zeta(3)\). Our doubled circuit recovers this normalization on the open fibre. We identify the corresponding rational motivic gluing class on a proper singular model and compute its rigid syntomic image. The comparison of constants concerns the normalized Frobenius scalar.

The distinction between the incidence class and the regulator on a smooth fibre can be measured explicitly. In the notation of Section~\ref{semistable}, let \(b_*\) denote the monodromy coordinate and \(c_*\) the de Rham coordinate after eliminating the Frobenius entry in the semistable complex. Write \(\rho_d\) for the double residue at \(x=y=1\) on the chart above the first component as defined in Section~\ref{obstruction}. We write \(D_n=\sum_{a+b+c+d=n}\binom{n}{a,b,c,d}^2\) for the Domb numbers, starting with \(1,4,28,256\). Their binomial formula in Section~\ref{obstruction} follows by grouping the four indices in pairs and applying Vandermonde's identity twice.

\begin{theorem}\label{smoothmain}
After \(t=-\lambda^2\) the torus symbol extends to the semistable modification with central restriction the pullback of \(\bar\xi\). Let \(\ell\) be any uniformizer of \(\Qp\) with \(p\ge5\) and put \(t=-\ell^2\). On \(X_t\) the syntomic regulator of any motivic lift of the open symbol satisfies
\[
 b_*=0,\qquad \rho_d(c_*)=-J(t),\qquad
 J(t)=\frac12\sum_{n\ge0}\frac{D_n}{64^n(n+1)}t^{n+1}.
\]
Here \(v_p(J(t))=2\). In particular the regulator lies outside the line obtained from the central incidence class in Proposition~\ref{nearby}. The étale regulator is nonzero on the Tate quotient of Corollary~\ref{etale}. Proposition~\ref{exponential} gives an integral multiplicative coordinate with logarithm \(-J(t)\).
\end{theorem}

For the modular statement let \(q=\exp(2\pi i\tau)\), \(D=q\,d/dq\),
\[
 g=\frac{E_4(q)-E_4(q^2)-9E_4(q^3)+9E_4(q^6)}{240},
 \qquad E(q)=\sum_{n>0}\frac{[q^n]g}{n^3}q^n.
\]
Here \(E_4(q)=1+240\sum_{n>0}\sigma_3(n)q^n\). In the ordinary Tate frame \((\omega,u)\), the vector \(u\) spans the unit-root part. The symbol \(V\) on a \(q\)-expansion means \(q\mapsto q^p\).

\begin{theorem}\label{modmain}
There is a motivic Eisenstein class on the fibre square of the universal elliptic curve at full level six with de Rham form \(12g\,\omega^2d\log q\). For every \(p\ge5\) the rigid component of its ordinary syntomic pair has expansion
\begin{equation}\label{Domb}
 \alpha=\tfrac12D^2\RR\,\omega^2-D\RR\,\omega u+\RR\,u^2,
 \qquad
 \RR=7L_3+24(E-p^{-3}VE).
\end{equation}
After pullback to level \(36\), restriction to a smooth open and the symmetric-square projection, the same class computes the syntomic regulator of the transformed banana cycle with the factor \(1/48\) of \eqref{jbeta}, at every place of good extension of the correspondence and cycles. Only finitely many places need be excluded for fixed spreading data.
\end{theorem}

Thus the \(u^2\)-constant recovers the normalized Frobenius scalar. The other end of the symmetric square detects variation. With \(t=64\xi_D(q)\) in the Domb parameter of Section~\ref{modular}, Corollary~\ref{recovery} gives
\[
 \rho_d(c_*)=\frac83\sum_{j\ge0}p^{-j}[\omega^2]\alpha(q^{p^j}).
\]
The parameter \(q\) is the unique solution of \(64\xi_D(q)=-\ell^2\) in the open unit disc. The terms here are values of convergent series. We make no assumption about the specialization of a correspondence at a cusp.

There is also a comparison of classes on smooth fibres. Proposition~\ref{alternating} singles out the unique lift with the symmetry of the torus volume form. Proposition~\ref{absolute} identifies its full arithmetic syntomic regulator, after pullback to the common smooth modular base, with the projected Eisenstein regulator. This uses the cohomology of the family before restricting to the fibre. The comparison of a smooth regulator with the central incidence line is a separate question, answered by Theorem~\ref{smoothmain}.

The full de Rham calculation uses a second comparison, on the tube of the central fibre. In the logarithmic frame of Section~\ref{tube} the three entries for the alternating lift are
\[
 32D^2E,\qquad -32DE,\qquad
 -14(1-p^{-3})^{-1}L_3-48E .
\]
Theorem~\ref{fullvector} determines the integration constant by restriction to the proper strata. The last entry also gives the normalized complex amplitude after changing the field constant and multiplying by \(-1/2\). Section~\ref{threshold} quantifies the cancellation at the first singularity of the homogeneous equation. Sections~\ref{eight}--\ref{ringclass} give a separate application to two level-eight sums. A Hecke projection removes the obstruction to realizing the coefficient tests by cusp residues. We combine their point-valued motivic boundaries with the Frobenius correspondence of the modular form \(\eta(2\tau)^4\eta(4\tau)^4\). The finite determinant test of Theorem~\ref{finiteart} holds at every prime \(p\ge5\). The passage to the completed cokernel uses the estimates recorded in Hypothesis~\ref{height} from \cite{PG19}. Theorem~\ref{independent} establishes independence for auxiliary Frobenius tests. Corollary~\ref{global} identifies the remaining infinitude problem with infinite degree of an explicit extension.

\begin{figure}[H]
\centering
\begin{tikzpicture}[node distance=5mm and 7mm]
\node[outside] (field) {Field regulators\\at \(-1\)};
\node[inside,right=of field] (triangle) {Triangle descent\\and doubled circuit};
\node[outside,right=of triangle] (mod) {Modular pullback\\and Eisenstein classes};
\node[result,below=of field] (sing) {Central regulator\\Theorem~\ref{main}};
\node[inside,below=of triangle] (models) {Model and lift\\Proposition~\ref{lift}};
\node[result,below=of mod] (tate) {Tate expansion\\Theorem~\ref{modmain}};
\node[result,below=of sing] (near) {Incidence line\\Proposition~\ref{nearby}};
\node[inside,below=of models] (chart) {Cup product and\\double residue};
\node[inside,below=of tate] (period) {Domb period\\Proposition~\ref{primitive}};
\node[result,below=of chart] (smooth) {Smooth regulator\\Theorem~\ref{smoothmain}};
\node[inside,below=of near] (alt) {Alternating lift\\Proposition~\ref{alternating}};
\node[result,below=of alt] (absolute) {Arithmetic comparison\\Proposition~\ref{absolute}};
\node[result,below=of period] (recover) {Recovery formula\\Corollary~\ref{recovery}};
\node[result,below=of smooth] (full) {Logarithmic frame\\Theorem~\ref{fullvector}};
\draw[arr] (smooth)--(full);
\draw[arr] (alt)--(full);
\draw[arr] (recover)--(full);
\draw[arr] (field)--(sing);
\draw[arr] (triangle)--(sing);
\draw[arr] (triangle)--(models);
\draw[arr] (mod)--(tate);
\draw[arr] (sing)--(near);
\draw[arr] (models)--(near);
\draw[arr] (models)--(chart);
\draw[arr] (chart)--(period);
\draw[arr] (chart)--(smooth);
\draw[arr] (near)--(smooth);
\draw[arr] (smooth)--(alt);
\draw[arr] (alt)--(absolute);
\draw[arr] (mod.east)--++(7.5mm,0)|-([yshift=-3mm]full.south)-|(absolute.south);
\draw[arr] (period)--(smooth);
\draw[arr] (smooth)--(recover);
\draw[arr] (period)--(recover);
\draw[arr] (tate.east)--++(4mm,0)|-(recover.east);
\end{tikzpicture}
\caption{The central and moving coordinates. Dashed vertices indicate external inputs.}
\end{figure}

\section{The proper zero fibre}\label{geometry}
We give a split compactification that retains the symbol on the open fibre. In \(\PP^3_R\) with homogeneous coordinates \([w:x:y:z]\) blow up the four coordinate points and then the disjoint strict transforms of the six coordinate lines. Denote the result by \(P\). This is the smooth toric variety of flags of proper nonempty subsets of the four coordinates. Inversion on the torus extends to an involution \(j\) since complementation reverses flags. The strict transform \(Y_1\) of \(w=x+y+z\) is the blow-up of a plane at six split points. Indeed the plane misses the four coordinate points and meets each coordinate line transversally in one point. Put \(Y_2=jY_1\).

\begin{lemma}\label{compact}
The closure of the pencil in \(P\times\mathbb A^1\) has reduced fibre \(Y=Y_1\cup Y_2\) at zero. Its double curve \(\bar C\) is a triangle of three projective lines. The six endpoints added to the open lines are distinct smooth points of \(\bar C\). At each of the six points the total space has equation \(ab=ts\) in étale coordinates. It is smooth along the remainder of the zero fibre.
\end{lemma}
\begin{proof}
In the torus the equation of \(B=0\) on \(z=1-x-y\) is, up to a unit, \((1-x)(1-y)(x+y)=0\). Its three components have one coordinate \(1\) and the remaining coordinates opposite. At each of their three vertices the branches are transverse in the plane.

For a boundary divisor indexed by a subset \(I\), set the coordinates in \(I\) equal to \(s\) times units, and keep the other coordinates units. The leading plane equation involves the complement of \(I\) and the leading reciprocal equation involves \(I\). Both can vanish only for \(|I|=2\). There each is a linear condition on one of the two independent ratios, giving one transverse point of intersection. On a smaller orbit the two extreme blocks of the flag would both have to have at least two elements. This is impossible with a nonempty intervening block. This also checks that the six missing ends of the three copies of \(\Gm\) account for the whole boundary of the double curve.

The product of the two leading equations, before restricting to the divisor, is \(sAB\) up to a unit. Equivalently the Laurent function \(AB\) has a simple pole at the generic point of each boundary divisor. The closure is obtained by clearing these poles, so its zero fibre is the union asserted. At a boundary point where both factors vanish the two factors and \(s\) give parameters, yielding \(ab=ts\) after absorbing a unit. At other boundary points on the zero fibre the surviving plane equation is smooth. In the torus the total space is the graph of \(AB\).
\end{proof}

The pencil on the torus fixes the interpretation of the class. Any motivic lift of the torus symbol to the total space that can be pulled back to this zero fibre gives \(\bar\xi\) there by the uniqueness below. The calculation does not require a choice of rational equivalence extending a cubical cycle through the six singularities.

\section{Two connecting homomorphisms}\label{descent}
We use descent for Beilinson motives \cite[Chapter~14]{CD}. For a union \(D_1\cup D_2\) the relevant triangle uses the difference of the restrictions to \(D_1\cap D_2\). We choose the boundary sign dual to the map on chains sending a cycle written \(\beta_1+\beta_2\) to \(\partial\beta_1\) on the intersection. For a triangular curve use its normalization and the three nodes. The row of constants is the incidence complex of a triangle. Evaluation on the oriented circuit identifies its degree-one cohomology with the coefficient group. We use the inverse of this evaluation followed by the boundary, and then the boundary for the union. This defines \(\partial\) in Theorem~\ref{main}. These conventions apply equally to the open lines.

\begin{lemma}\label{descentlemma}
The map \(\partial\) for \(Y\) is an isomorphism. For \(U\) it is injective with image the kernel of restriction to \(U_1,U_2\). The product \(\xi\) belongs to this kernel, and restriction from \(Y\) to \(U\) induces the identity on its field coordinate.
\end{lemma}
\begin{proof}
Write \(H^a(T,b)=H^a_{\M}(T,\Q(b))\) in this proof. By localization, the calculation of the rational \(K\)-groups of finite fields and Borel's ranks \cite{Quillen,Borel,BBJR},
\[
 H^1(R,3)=\Q\zeta_{\M}(3),\quad
 H^2(R,3)=H^3(R,3)=H^1(R,2)=H^0(R,2)=0.
\]
For \(H^3(R,3)\) one takes the Adams weight three part of \(K_3(R)_\Q=0\). The projective bundle and blow-up formulas give \(H^2(Y_i,3)=H^3(Y_i,3)=0\), and \(H^1(Y_i,3)=H^1(R,3)\). For each projective or punctured line in the triangle the group in degree one and twist three is \(H^1(R,3)\), and the group in degree two is zero. The normalization square therefore identifies \(H^2(\bar C,3)\) and \(H^2(C,3)\) with the cokernel of the incidence map on \(H^1(R,3)\). Restriction between them is the identity in the circuit coordinate.

On \(U_1\), remove \(x=1\). The result is \((\mathbb A^1-\{0,1\})^2\) in coordinates \(x\) and \(v=y/(1-x)\). The deleted line is \(\Gm\). Localization and the same field vanishings give \(H^2(U_1,3)=0\). Indeed the degree-two group on the complement is built from \(H^2(R,3),H^1(R,2),H^0(R,1)\), and the support term is \(H^0(\Gm,2)=0\). Restriction in degree three is injective since \(H^1(\Gm,2)=0\). In these coordinates \(y=(1-x)v\), \(z=(1-x)(1-v)\). Expanding the symbol and applying the two Steinberg relations gives zero. Inversion gives the same statements on \(U_2\). The two exact sequences for the unions now prove all assertions.
\end{proof}

\section{A doubled circuit and the real regulator}\label{real}
We compute the field coordinate on \(U\), where all three functions are units. The real regulator of their product can be calculated by the Deligne cup product, using the natural multiplicative regulator on the smooth terms of the descent diagram \cite{BNT,CD}. We record the chain convention explicitly. On a piecewise smooth two-sphere mapping to the two components, with equator mapping to their intersection, let \(X\) be a continuous logarithm of \(x\) on the sphere. The evaluation is
\begin{equation}\label{cup}
 \Re\int X\,d\log y\wedge d\log z .
\end{equation}
Indeed in the Deligne complex a unit with a chosen logarithm has primitive \(\log f\) and curvature \(df/f\). The cup product with the other two units is represented, in the primitive component, by the primitive of the first times the two curvatures. This is also obtained from the cone product by choosing the real cochain of the first unit to be zero on the lifted chain. The two primitives agree along the equator, so the boundary term in the difference complex is zero. The degree-three curvature vanishes on the two surfaces. Changing the logarithm by \(2\pi i k\) changes the integral by a period in \(\R(3)\). Equivalently one may triangulate the sphere and use the same lift on every face. This calculation uses the product of three degree-one characters, with no alternating factorial.

\begin{proposition}\label{double}
If \(\xi=\partial c\) on \(U\), then \(r_\infty(c)=14\zeta(3)\).
\end{proposition}
\begin{proof}
Let \(s_\pm(\theta)=\exp(\pm i\theta)\), \(0\le\theta\le\pi\). Use the following three arcs in order, then take their images under inversion in the same order:
\[
 (1,s_+,-s_+),\qquad(s_+,-s_+,1),\qquad(-s_-,1,s_-).
\]
The two traversals start and end at \(P=(1,1,-1)\). Their concatenation \(\gamma\) has zero winding in each torus coordinate. It bounds a disc \(\beta_1\) in \(U_1(\C)\). To verify this, the complement of \(x=1\) used in Lemma~\ref{descentlemma} has fundamental group \(F_2\times F_2\), with factors for \(x\) and \(v\). Restoring the line kills the meridian represented by a loop about \(1\) in the first factor times a loop about infinity in the second, up to conjugation. This follows by holding \(y\) constant and taking a small circle about \(x=1\). In the quotient both loops are central, so both free factors become abelian. The three coordinate windings distinguish the three remaining generators, as is also seen from meridians of the three deleted lines in the affine plane. Hence zero windings suffice. We may take a piecewise smooth filling.

Inversion on \(\gamma\) is a shift by three arcs. Glue \(\beta_1\) to \(-j_*\beta_1\) by this shift to form a sphere \(\beta\). Its image under the two homology boundaries traverses the graph twice. Consequently evaluation of the real regulator on \(\beta\) gives \(2r_\infty(c)\). Let \(X,Y',Z'\) be logarithms of \(x,y,z\) on the first disc starting at \(0,0,i\pi\). On the equator \(X\) changes to \(-X\) after the shift. Thus \(X\) glues to its negative on the inverted disc. The two contributions to \eqref{cup} are equal.

On the first disc, away from \(x=1\),
\[
 X\,d\log y\wedge d\log z
 =\frac{X}{yz}\,dx\wedge dy
 =d\left((Z'-Y')\,\frac{X}{1-x}\,dx\right).
\]
The primitive is regular on the arcs with \(x=1\), where \(X=0\). A collar of these arcs can be kept on that branch. Make the filling transverse to \(x=1\) elsewhere. At an interior intersection the limiting values of \(X\) and \(Z'-Y'\) are \(2\pi i m\) and \((2l+1)\pi i\) for integers \(m,l\). The integral on a small circle tends to a real multiple of \(2\pi i\), since the product of the limiting values is real. Thus the real part of Stokes' formula has no interior correction.

On the second arc \(X=i\theta\), \(Z'-Y'=i(\pi-\theta)\). On the third, the path of \(x\) is reversed and \(Z'-Y'\) has the opposite sign at the same \(x\). The first arc contributes zero. Since
\[
 \Re\frac{dx}{1-x}=-\tfrac12\cot(\theta/2)\,d\theta
 \quad (x=e^{i\theta}),
\]
the first traversal contributes
\[
 \begin{aligned}
 \int_0^\pi \theta(\pi-\theta)\cot(\theta/2)\,d\theta
 &=-2\int_0^\pi(\pi-2\theta)\log|1-e^{i\theta}|\,d\theta\\
 &=4\sum_{n\ge1}\frac{1-(-1)^n}{n^3}=7\zeta(3).
 \end{aligned}
\]
For the second equality use the Fourier expansion of the logarithm, first with radius less than one and then in \(L^1\). The second traversal gives the same real part. In fact \(Y',Z'\) at its start are \(2\pi i,i\pi\), and on its second arc both \(X\) and \(Z'-Y'\) are the negatives of their previous values. The first disc therefore contributes \(14\zeta(3)\). The sphere gives \(28\zeta(3)\), proving the assertion.
\end{proof}

The doubled circuit accounts for the integer \(14\), independently of the normalization of the holomorphic two-form. For the amplitude normalization one further multiplies by the residue
\[
 \Res_{x=1}\Res_{y=1}\frac{dx\wedge dy}{(1-x)(1-y)(x+y)}=\frac12
\]
with the orientation of the ordered coordinate circles. This is the factor in the zero-fibre calculation of \cite[Theorem~7.2.1]{BKV}.

\section{The field class and rigid syntomic descent}\label{field}
We keep track of the distinction between a scalar in a Frobenius mapping cone and its value after applying the inverse Euler operator. Use the Chern character convention for both regulators.

\begin{lemma}\label{fieldlemma}
For \(p\ge5\) the field class with \(r_\infty(\zeta_{\M}(3))=\zeta(3)\) has rigid syntomic value
\[
 r_{\log,p}(\zeta_{\M}(3))=(1-p^{-3})^{-1}L_3 .
\]
\end{lemma}
\begin{proof}
Use the common field element represented by \([-1]_3\) with rational coefficients in \cite[Theorems~4.7 and 4.14, Remark~4.16, proof of Proposition~4.17 for \(N=2\)]{BBJR}. The comparison of signs in that remark is important. Its real regulator is \(2!\Li_3(-1)=-3\zeta(3)/2\) and the logarithmic syntomic coordinate is \(2!\Li^{\rm Col}_3(-1)\). Here the logarithm of \(-1\) is zero, so the modified polylogarithms give the same values. This class spans \(K_5(\Q)_\Q^{(3)}\). Quillen localization identifies it with a class over \(R\), and \(-1\) and \(2\) are units at \(p\). Multiplying by \(-2/3\) gives \(\zeta_{\M}(3)\). The distribution relation and Coleman's evaluation at one give
\[
 \Li^{\rm Col}_3(-1)=-\tfrac34(1-p^{-3})^{-1}L_3 .
\]
For clarity, the distribution identity is \(\Li_3(x)+\Li_3(-x)=\frac14\Li_3(x^2)\). It holds under Coleman continuation and then in the restricted limit at \(x=1\), since the term at \(-1\) is regular. This proves the lemma, without any nonvanishing assumption on \(L_3\).
\end{proof}

For the point \(\operatorname{Spec}\Zp\) the rigid cone for twist three has zero filtered degree-zero term. The raw Frobenius coordinate of a logarithmic value \(v\) is
\begin{equation}\label{raw}
 c_{\varphi}=(1-p^{-3})v .
\end{equation}
This is the difference of normalizations in \cite[Remark~1.13]{BdJ}. We take the sign with the map \(1-p^{-3}\varphi\), where the untwisted Frobenius on \(\Qp\) is the identity. The same convention is used in the modular calculation.

For singular schemes over \(\Zp\) we use the rigid syntomic spectrum of D\'eglise and Mazzari \cite[Sections~2.1, 2.2 and 3.5--3.7]{DM}. It satisfies descent, the regulators commute with connecting maps, and its Chern classes on smooth schemes agree with Besser's by \cite[Remark~3.7.2]{DM}. This gives a regulator on \(Y_{\Zp}\), without asserting that \(Y_{\Zp}\) is smooth.

\begin{proof}[Proof of Theorem~\ref{main}]
Lemma~\ref{descentlemma} and Proposition~\ref{double} prove the motivic assertion since the real regulator is injective on the field line. For the syntomic assertion use the point cone and then the projective bundle and blow-up formulas. They give, respectively,
\[
 H^2_{\syn}(\Zp,3)=H^0_{\syn}(\Zp,2)=0,\qquad
 H^2_{\syn}(Y_{i,\Zp},3)=0.
\]
The same degree-two vanishing holds for the projective lines of \(\bar C\). Their degree-one cohomology in twist three is that of the point. The two exact sequences of Section~\ref{descent} therefore give
\[
 H^1_{\syn}(\Zp,3)\xrightarrow[\ \partial\ ]{\ \sim\ }
 \ker\left(H^3_{\syn}(Y_{\Zp},3)\longrightarrow
             \bigoplus_{i=1}^2 H^3_{\syn}(Y_{i,\Zp},3)\right).
\]
The image of \(\bar\xi\) has coefficient \(14r_{\log,p}(\zeta_{\M}(3))\) by functoriality. Apply Lemma~\ref{fieldlemma} and \eqref{raw}.
\end{proof}

\section{Semistable reduction and the incidence class}\label{semistable}
We now relate the preceding calculation to the weight-zero line of a smoothing. We give the modification and the map on that line explicitly. The parameter of the pencil and the uniformizer of a \(p\)-adic field play different roles until the last step.

\subsection{A split model}
First blow up the ideal of \(Y_1\) in the total pencil. Off the six boundary points this is a Cartier divisor. At \(ab=ts\) the charts for the blow-up of \((a,t)\) have \(a=tv,\ s=vb\), or \(t=av,\ b=vs\). Thus the total space is smooth there, the double curve is unchanged, and one plane component acquires one blow-up at each of the six boundary points. Call the resulting components \(Y'_1,Y'_2\). The fibre is still not a simple normal crossings divisor at the three vertices in the torus.

\begin{lemma}\label{model}
After the base change \(t=-\lambda^2\) there is a proper modification, an isomorphism for \(\lambda\ne0\) near zero, with strictly semistable central fibre \(D_0\). Its components are two disjoint end components and three intermediate surfaces \(E_x,E_z,E_y\). Its dual complex is the suspension of the triangle. All strata are split over \(R\).
\end{lemma}
\begin{proof}
Near a vertex, say \((1,1,-1)\), use \(a=A,\ v=1-x,\ w=1-y\). Then \(B=-ac+vwd\) for units \(c,d\) with \(c=1\) at the vertex. This follows by restricting \(B\) to \(a=0\) and differentiating with respect to \(a\) there. Taking the étale square root of \(c\) with value one, replacing \(a\) by \(a\sqrt c\) and \(v\) by \(vd/\sqrt c\), the new equation reads
\[
                  \lambda^2=a(a-vw).
\]
The other vertices follow by permutation. The sign of the quadratic base change makes the two points below rational.

Blow up the ideal of the reduced inverse image of the first component, locally \((a,\lambda)\), using \(a\) for a local equation of \(Y'_1\) before base change. At a smooth point of the double curve this is the usual resolution of \(ab=\lambda^2\), inserting a projective line. At a vertex the two charts are
\[
 \lambda=a\mu,\quad a(1-\mu^2)=vw,
 \qquad
 a=\lambda\nu,\quad \lambda(\nu^2-1)=\nu vw .
\]
At \(\mu=0\) and \(\nu=0\) the parameter is a unit times a product of three parameters. The two remaining singular points are \(\mu=\pm1,\ a=v=w=0\). Writing \(b=1-\mu^2\) gives \(ab=vw\), with \(\lambda\) a unit times \(a\). Resolve by blowing up \((a,v)\). On the two charts \(v=ar,\ b=rw\) and \(a=vr,\ w=rb\), the divisor of \(\lambda\) is respectively \(a=0\) and \(vr=0\). These choices globalize by blowing up successively the strict transforms of the intermediate components in a fixed order. A centre is Cartier away from the unresolved points.

There is one ruled component over each projective line of \(\bar C\), with possible point blow-ups in the last step. The two end components meet each such surface in disjoint sections, each projecting isomorphically to that line. Where two lines meet, their intermediate surfaces meet in a projective line with one triple point at each end. The two displayed resolution charts preserve that double line and add no component. The intermediate surfaces are split ruled surfaces before the point blow-ups, as the two disjoint sections trivialize the projective bundle locally with diagonal transition maps. Thus all double curves are projective lines and the six triple points give the two cones on a triangle.
\end{proof}

\subsection{Tracking the generator}
Let \(\pi_0:D_0\to Y\) be the contraction. The pullback of \(\partial c\) is the incidence class of \(c\) on the suspended triangle, with multiplicity one. To see the multiplicity, put all three intermediate components together with the first end in \(D_+\), and let \(D_-\) be the other end. Then \(D_+\) maps to \(Y_1\), \(D_-\) to \(Y_2\), and \(D_+\cap D_-\to\bar C\) is an isomorphism. Naturality of the two boundaries gives the assertion. At the level of incidence cochains, the two halves are a contractible cone and a vertex, glued along the triangle in the intersection diagram. The connecting map evaluates once on the oriented suspended cycle. In particular the quadratic change of parameter introduces no factor two on this class.

The same conclusion follows from the spectral sequence for the strata of \(D_0\). In twist three the degree-two motivic groups of the components and the double curves vanish. In degree one the row consists of the field line on the five vertices, nine edges and six faces. In total degree three its rightmost cohomology is \(H^2(\Delta_0,\Q)\otimes H^1_{\M}(R,\Q(3))\), where \(\Delta_0\) denotes the dual complex. There is no incoming higher differential since the degree-two groups on components vanish. For rigid syntomic cohomology over \(\Zp\) the same argument identifies the corresponding subspace with one copy of \(H^1_{\syn}(\Zp,3)\). This statement concerns the incidence subspace, regardless of additional classes on the components.

\subsection{The semistable complex}
Set \(\lambda=p\) over \(\Zp\). The local charts above give a proper strictly semistable model of the smooth K3 fibre \(X_{-p^2}\) with special fibre \(D_{0,\F_p}\). Indeed, at a crossing its equation is a product of distinct parameters equal to \(p\) times a unit. The generic parameter avoids \(0,4,16,\infty\). Write
\[
 D_{\HK}=H^2_{\HK}(D_{0,\F_p}),\qquad D_{\dR}=H^2_{\dR}(X_{-p^2}/\Qp).
\]
Use the log structure from this semistable model. In the weight spectral sequence of Mokrane \cite[Section~3]{Mok}, the weight-zero row is the alternating restriction complex
\[
 \Qp^{5}\longrightarrow\Qp^{9}\longrightarrow\Qp^{6}.
\]
Its degree-two cohomology is \(W_0D_{\HK}=\Qp e_\Delta\), with \(e_\Delta\) evaluating to one on the oriented sphere. Indeed only the degree-zero cohomology of the strata occurs in this row. All higher-weight rows have Frobenius eigenvalues of strictly positive weight by the split Tate descriptions of the strata, so no higher differential touches the weight-zero term. In particular
\[
 \varphi e_\Delta=e_\Delta,\qquad N e_\Delta=0 .
\]
The latter follows also from \(N\varphi=p\varphi N\) and the absence of negative slopes. Write \(\iota:D_{\HK}\to D_{\dR}\) for Hyodo--Kato comparison. Its restriction to this line is independent of the change of uniformizer, since the change acts by an exponential of \(N\).

For clarity we specify the map from the central incidence line to the nearby complex. We use the three-term semistable complex of \cite[formula~(2), Proposition~3.8 and Theorem~4.8]{NN}, with \(\varphi_3=p^{-3}\varphi\). Since \(\Fil^3D_{\dR}=0\), it takes the form
\begin{equation}\label{stcomplex}
 D_{\HK}\xrightarrow{d_0}D_{\HK}\oplus D_{\HK}\oplus D_{\dR}
            \xrightarrow{d_1}D_{\HK},
\end{equation}
where
\[
 d_0 x=((1-\varphi_3)x,Nx,\iota x),\qquad
 d_1(a,b,c)=Na-(1-p\varphi_3)b.
\]
These choices fix the sign of the cone. The relation for \(N\) gives \(d_1d_0=0\). For the point line send a raw coordinate \(c\) to \((c e_\Delta,0,0)\). This is the map induced on the point complex by inclusion of the weight-zero Hyodo--Kato and de Rham lines, following the identification of the central coefficient by incidence.

\begin{proposition}\label{nearby}
This map is injective in degree one. The image of the syntomic regulator of \(\pi_0^*\bar\xi/2\) in the complex \eqref{stcomplex} is represented by
\[
 (7L_3 e_\Delta,0,0)
 \quad\text{or, equivalently,}\quad
 (0,0,-7(1-p^{-3})^{-1}L_3\,\iota e_\Delta).
\]
It defines a class in logarithmic syntomic cohomology of degree three of the semistable model with twist three.
\end{proposition}
\begin{proof}
The first representative is a cocycle since \(Ne_\Delta=0\). A boundary of this form has \(\iota x=0\) and hence \(x=0\). Subtracting \(d_0(7(1-p^{-3})^{-1}L_3 e_\Delta)\) gives the second representative. The scalar follows from the preceding incidence calculation. In the spectral sequence of the three-column semistable complex, the term in bidegree \((1,2)\) has no possible higher incoming or outgoing differential. The terms \((0,3)\) and \((2,1)\) vanish since the smooth generic fibre is a K3 surface. This identifies the indicated degree-one cohomology with degree three of the log-syntomic complex.
\end{proof}

The construction specifies a map on the incidence subspace. It does not identify a specialization morphism on all of rigid syntomic cohomology. In particular \(\pi_0^*\bar\xi\) is a class on the central scheme over \(R\), and we use its field coefficient on the common dual complex. We do not reduce a \(K_5(\Q)\)-class to \(K_5(\F_p)_\Q\), which is zero. We will compare the two classes inside the full semistable complex.

\subsection{A criterion for the full class}
We first reduce equality with a regulator on a smoothing to two conditions. Put \(T=1-p^{-3}\varphi\) and \(B=1-p^{-2}\varphi\) on \(D_{\HK}\). The weight spectral sequence gives only the eigenvalues \(1,p,p^2\) on this space. Indeed the components have split Tate cohomology, as do the intersections, and the three possible weights in total degree two are \(0,2,4\). The weight-four term is the kernel of the alternating Gysin map from the six triple points to the nine double curves, with the indicated Tate twists. In the bases of points and lines its matrix is the transpose of the last incidence matrix, with compatible orientations. Thus its dimension is one. It survives since the other rows have different weights. Consequently \(T\) is invertible and \(\ker B\) has dimension one, even without assuming semisimplicity on the middle weight.

\begin{corollary}\label{test}
The degree-one cohomology of \eqref{stcomplex} is isomorphic to \(\ker B\oplus D_{\dR}\) by
\[
 [a,b,c]\longmapsto
 \left(b-NT^{-1}a,\ c-\iota T^{-1}a\right).
\]
In particular a regulator represented by \((a,b,c)\) on the smooth lift agrees with the normalized incidence class of Proposition~\ref{nearby} precisely when
\[
 b=NT^{-1}a,\qquad
 c-\iota T^{-1}a=-\frac{7L_3}{1-p^{-3}}\,\iota e_\Delta .
\]
\end{corollary}
\begin{proof}
Subtract \(d_0(T^{-1}a)\). The new first entry vanishes and the cocycle identity puts the second entry in \(\ker B\), since \(NT=BN\). A representative with zero first entry is unique by invertibility of \(T\). Conversely any pair in the displayed direct sum gives a cocycle with first entry zero. Apply this calculation to the representative of Proposition~\ref{nearby}.
\end{proof}

The first condition detects a possible monodromy contribution. The second is an equality of de Rham vectors. Even knowing the coefficient in the incidence direction would leave the image in \(D_{\dR}/\Qp\iota e_\Delta\) to determine. This quotient has dimension \(21\) for the K3 surface.

\section{Lifting the symbol on the same model}\label{extension}
We construct a motivic lift before taking any \(p\)-adic realization. This step permits a comparison of two restrictions of the same class. Throughout this section one may shrink the parameter line by an open neighbourhood of its zero section over \(R\).

Let \(\mathbf X\) be the total space of Lemma~\ref{model} over that neighbourhood in the \(\lambda\)-line. Write \(\mathbf U\) for the inverse image of the torus. In particular the exceptional surfaces over the open double curve are included in \(\mathbf U\). Put \(D_0^\circ=D_0\cap\mathbf U\).

\begin{lemma}\label{pair}
The total space \(\mathbf X\) is regular. The horizontal boundary and the fibre at zero have simple normal crossings. For any \(p\ge5\), after setting \(\lambda=\ell\) with \(v_p(\ell)=1\), the resulting model \(\mathcal X\) over \(\Zp\), with torus open \(\mathcal U\), gives a proper strictly semistable pair in the sense of \cite[Definition~3.4]{EY}. Its generic fibre \(X_t\) is a smooth K3 surface, where \(t=-\ell^2\).
\end{lemma}
\begin{proof}
The charts in Lemma~\ref{model} away from the toric boundary give the assertion there. Along a boundary orbit where only one leading equation vanishes, its differential in an orbit coordinate is nonzero. In fact at least two coordinates occur in that linear equation, or in the corresponding linear equation in reciprocal coordinates. The independent boundary parameters therefore remain part of a regular system of coordinates after elimination. At the six exceptional points, the original horizontal boundary is given by \(s=0\) in \(ab=ts\). In the chart \(a=tv,\ s=vb\) its reduced inverse image is \(vb=0\), with the parameter independent. In the other chart \(t=av,\ b=vs\), it is \(s=0\). Resolving \(av=-\lambda^2\) leaves \(s\) as an independent parameter. This verifies the assertion on the boundary including all intersections. The charts also show that the irreducible components are distinct along their intersections. Thus one has strict charts by taking local equations of the individual divisors and absorbing a unit into one of the vertical equations. Properness permits shrinking away from the zero section. Every section \(\lambda=\ell\) as in the statement factors through this neighbourhood since its closed point does. Replacing \(\ell\) by \(p\) times a unit preserves the strict charts.

On a smooth nonzero fibre the modifications have no effect. The Laurent function \(AB-t\) has pole divisor the reduced toric boundary, so \(X_t\) is anticanonical in \(P\). Adjunction gives trivial canonical bundle. The exact sequence for this divisor, Serre duality and the vanishing of higher structure-sheaf cohomology on \(P\) give \(H^0(\mathcal O_{X_t})=\Qp\) and \(H^1(\mathcal O_{X_t})=0\). The vanishing on \(P\) also follows from the description by smooth blow-ups of projective space. This proves the K3 assertion.
\end{proof}

\begin{proposition}\label{lift}
The product \(\{x,y,z\}\) on \(\mathbf U\) extends to a unique class
\(\mathbf Z\in H^3_{\M}(\mathbf X,\Q(3))\). Every such extension satisfies
\[
 \mathbf Z|_{D_0}=\pi_0^*\bar\xi .
\]
\end{proposition}
\begin{proof}
We spell out the support argument over \(R\). For a closed subset \(Z\) of codimension at least two in the regular total space,
\(H^4_{\M,Z}(\mathbf X,\Q(3))=0\).
Indeed, by localization, continuity and absolute purity \cite[Theorem~14.4.1]{CD}, the groups to test at points of codimension \(c\ge2\) are
\[
 H^{4-2c}_{\M}(\kappa,\Q(3-c))
       =K_2(\kappa)_{\Q}^{(3-c)}=0.
\]
The last equality follows from generation of the second \(K\)-group of a field by symbols, all of Adams weight two. More explicitly, restrict to regular dense opens of the components of the support and then to their generic points. A class which dies there dies on a smaller dense open and comes from support of higher codimension. Iteration proves the vanishing. The same reasoning reduces the obstruction in degree four for a divisorial support to its generic residues.

To compute those residues use the signed homogeneous coordinates \(u_0=w,\ u_1=-x,\ u_2=-y,\ u_3=-z\). The symbol on the torus is unchanged rationally by these signs. At a boundary divisor associated with a partition \(I\sqcup J=\{0,1,2,3\}\), entries in \(I\) vanish to order one relative to those in \(J\). There is no other horizontal boundary divisor to check, since the modifications over the six points add no divisor over the toric boundary. Choose one index in each block. The ratio of those two entries and the ratios to the chosen index within each block form an integral basis of the character lattice. Indeed they are the three edge ratios of a tree on four vertices. Up to sign the tame residue is therefore the two-entry symbol of the within-block ratios. On each irreducible component of the boundary intersection either
\(\sum_{j\in J}u_j=0\) at leading order or the leading reciprocals of the \(I\)-coordinates sum to zero. A two-element relation gives a ratio \(-1\), and a three-element relation gives the Steinberg relation after signs and possibly inversion. A one-element sum cannot vanish. All residues vanish, proving existence by localization. Vertical components lie generically in the torus and introduce no additional residues.

The same reasoning shows that the support group in degree three for the boundary is zero. In codimension at least two the field groups
\(H^{3-2c}_{\M}(\kappa,\Q(3-c))\)
vanish by the descriptions of weights one and zero and vanishing in negative weights \cite[Lectures~3 and 4]{MVW}. In codimension one the boundary fields are rational over \(\Q\). Indeed each leading equation cuts out a rational curve in the open orbit of a boundary divisor, independently of the parameter. For a field \(F\), homotopy invariance and localization on \(\mathbb A^1_F\) give
\(H^1_{\M}(F(s),\Q(2))=H^1_{\M}(F,\Q(2))\),
since \(H^0_{\M}(\kappa,\Q(1))=0\) at the closed points and the support group in degree one vanishes too. Iterating and using \(H^1_{\M}(\Q,\Q(2))=0\) proves uniqueness on the total space.

For uniqueness on \(D_0\), the strata spectral sequence of Section~\ref{semistable} gives
\[
 H^3_{\M}(D_0,\Q(3))=
 H^2(\Delta_0,\Q)\otimes H^1_{\M}(R,\Q(3)).
\]
Indeed the component groups in degree three vanish too, by the split ruled and blow-up descriptions and \(H^1_{\M}(R,\Q(2))=0\). The restriction of this line to \(D_0^\circ\) is injective. To see this, the end components there are \(U_1,U_2\), and the intermediate components are ruled over punctured lines, with possible point blow-ups. Their degree-two groups in twist three vanish by Lemma~\ref{descentlemma} and its proof. For the intermediate components use the projective bundle formula over \(\Gm\) and \(H^2_{\M}(\Gm,\Q(3))=0\). On the double curves the degree-one groups remain the field group, and all triple points remain. Thus the map on the last incidence quotient is the identity and there is no incoming higher differential. The two classes in the assertion agree on \(D_0^\circ\), which proves the claim.
\end{proof}

The proposition gives an actual lift over the parameter and hence one over \(\mathcal X\) by pullback. Uniqueness on the total space alone would not imply uniqueness on a smooth fibre over \(\Qp\). The next calculation applies to every lift on \(X_t\) with the prescribed open symbol.

\section{The obstruction on a smooth fibre}\label{obstruction}
Fix \(p\ge5\), \(v_p(\ell)=1\) and \(t=-\ell^2\). We apply the complex of Section~\ref{semistable} to \(X_t\), using the model of Lemma~\ref{pair}. The same incidence description and weight computation apply with \(\ell/p\) any unit. All cohomology in the calculation is rational. We keep the untwisted Frobenius on \(D_{\HK}\) and the sign \(+\iota\) in \(d_0\).

\subsection{A restriction that detects the top weight}
Set \(z_0=1-x-y\), \(v=1-x,\ w=1-y\). In \(\mathcal U\) take the open \(\mathcal V\) where
\[
 B z_0 (1-x)(1-y)(x+y)\partial_z(AB)
\]
is invertible. On this set the modification is trivial and \((x,y)\) are étale coordinates. Its special fibre is the complement in the affine plane of the six lines cut out by
\[
 m=xy z_0(1-x)(1-y)(x+y).
\]
Indeed \(B\) is a unit, so \(A=0\) on the special fibre, and
\begin{equation}\label{planeid}
 xy z_0 B(x,y,z_0)=-(1-x)(1-y)(x+y).
\end{equation}
The weak completion of \(\mathcal V\) is the graph over the weak completion of \(\Zp[x,y,1/m]\) of the branch \(z(t)\) of \(AB=t\) reducing to \(z_0\). For example, put
\[
 k=(1-1/x-1/y)z_0,\qquad Z=z(t)/z_0,\qquad
 Z^{-1}+kZ=1+k-t .
\]
At \(t=0\) the solution \(Z=1\) is simple since \(1-k=vw(x+y)/(xy)\). Successive solution in powers of \(t\) gives integral coefficients with pole orders and numerator degrees growing at most linearly. This follows also by expanding the square root of \((1-k)^2-2(1+k)t+t^2\) with initial value \(1-k\). One can avoid division by \(k\) by taking \(Z=2/(1+k-t+\sqrt{(1-k)^2-2(1+k)t+t^2})\). For \(t\in p\Zp\) the expansion and \(\log Z\) belong to the rational dagger algebra. Uniqueness on the weak completion follows by subtracting the two quadratic equations and using the unit derivative.

For a two-form in this algebra define \(\rho\) to extract the coefficient of \(v^{-1}w^{-1}dv\wedge dw\). For rational functions in the localization, expand all factors other than \(v,w\) as units at the origin. Their constant terms are \(p\)-adic units. Hence coefficient extraction is bounded by one on the integral localization and extends by continuity to the weak completion after inverting \(p\). It kills exact forms by Laurent differentiation, first on the localization and then by continuity. Equivalently this calculation takes the double residue on a product of annuli of radii sufficiently close to one from below. It does not require a map from the missing vertex to \(\mathcal V\).

On this smooth chart, rigid Hyodo--Kato cohomology is ordinary rigid cohomology of \(\mathcal V_0\), the special fibre, with \(N=0\). The comparison with cohomology of the weak lift is the usual de Rham identification. In the construction of \cite[Sections~1.3, 2 and 3.2]{EY} one can take the product lift over the log parameter, with the single vertical coordinate equal to the base parameter. The relative complex then consists of the ordinary forms of the smooth lift, the monodromy sequence splits by the product coordinate, and evaluation identifies the two lifts. In particular restriction gives maps
\[
 r_H:D_{\HK}\longrightarrow H^2_{\rig}(\mathcal V_0/\Qp),
 \qquad
 r_d:D_{\dR}\longrightarrow H^2_{\rig}(\mathcal V_0/\Qp),
 \qquad r_H=r_d\iota .
\]
Here the middle comparison uses specialization of forms as in \cite[(3.8)--(3.10)]{EY}. Put \(\rho_H=\rho r_H\) and \(\rho_d=\rho r_d\). The lift \(v\mapsto v^p,\ w\mapsto w^p\) of Frobenius preserves the weak localization, since the substituted denominators reduce to \(p\)-th powers of units. Laurent extraction gives
\[
 \rho_H\varphi=p^2\rho_H,\qquad \rho_H N=0 .
\]
In particular \(\rho_d(\iota e_\Delta)=0\).

\begin{lemma}\label{top}
The restriction of \(\rho_H\) to \(\ker(1-p^{-2}\varphi)\) is an isomorphism onto \(\Qp\).
\end{lemma}
\begin{proof}
The global residue
\[
 \Omega_t=\Res_{X_t}
   \frac{d\log x\wedge d\log y\wedge d\log z}{AB-t}
\]
is regular by the pole calculation of Lemma~\ref{compact}. On the chart it equals
\[
 \frac{d\log x\wedge d\log y}{z(t)\partial_z(AB)}
   =\partial_t\log Z\,d\log x\wedge d\log y .
\]
The constant term in \(t\) of this expression is \(dv\wedge dw/(vw(2-v-w))\) by \eqref{planeid}. Thus \(\rho_d(\Omega_t)\equiv1/2\pmod p\) by integrality of the expansion of \(\partial_t\log Z\). The functional \(\rho_H\) is nonzero since \(\iota\) is an isomorphism. It vanishes on all generalized eigenspaces other than the one for \(p^2\). The latter has dimension one by the computation preceding Corollary~\ref{test}.
\end{proof}

\subsection{A local cup product}
We specify the comparison used to pass from a motivic lift to this calculation. On smooth varieties over \(\Qp\) use the multiplicative motivic regulator defined by the syntomic ring spectrum of \cite[Section~5]{DN}, with the first Chern class convention of \cite[Section~5.1]{NN}. The component of a unit in filtered de Rham cohomology is \(d\log\) of that unit. The regulator on products of units uses their cup product. In particular we use the Chern character and do not insert a factor \(2!\) from the third Chern class.

On the two proper pairs \((\mathcal X,\mathcal X)\) and \((\mathcal U,\mathcal X)\) we use the functorial, product-compatible comparison of Ertl and Yamada \cite[Proposition~3.6, Theorem~4.1 and Corollary~4.2]{EY}. It identifies the syntomic complexes with those of the respective generic fibres. Restriction from these pairs to \(\mathcal V\) is then taken in their rigid theory, using \cite[(3.11)]{EY}. We do not need a comparison isomorphism for the nonproper model \(\mathcal V\).

For a unit \(f\) on \(\mathcal V\) denote by \(\kappa(f)\) the pullback of the degree-one syntomic unit on the standard pair \((\Gm,\PP^1)\) over \(\Zp\). For \(x,y,z\) these coincide with the restrictions from \((\mathcal U,\mathcal X)\). Indeed, each coordinate ratio defines a morphism from the flag compactification to \(\PP^1\), since on each flag chart the ratio or its reciprocal is regular. Pullback to the modification preserves these morphisms of pairs. On \(\mathcal V\) the classes \(\kappa\) are additive in the multiplicative argument and satisfy the Steinberg relation when both entries are units. For additivity pull the universal identity back from the two-dimensional torus, using a smooth proper toric compactification resolving multiplication to \(\PP^1\), obtained by blowing up the two indeterminacy corners. For Steinberg use the proper pair for \(\PP^1-\{0,1,\infty\}\). These identities hold on the compactifiable pairs by comparison and then on \(\mathcal V\) by functoriality. In particular the decomposition \(y=(1-x)h,\ z_0=(1-x)(1-h)\) with \(h=y/(1-x)\) gives
\begin{equation}\label{cupdiff}
 \kappa(x)\kappa(y)\kappa(z)
   =\kappa(x)\kappa(y)\kappa(z/z_0).
\end{equation}

Let \(\eta_t\in H^3_{\M}(X_t,\Q(3))\) be any class restricting to the torus symbol. Write \((a,b,c)\) for a representative of its regulator in \eqref{stcomplex}. Define the two coordinates from Corollary~\ref{test} by
\[
 b_* = b-NT^{-1}a,\qquad c_* =c-\iota T^{-1}a .
\]
Define a convergent scalar for \(t\in p\Zp\) by
\begin{equation}\label{defj}
 J(t)=\rho\big(\log Z\,d\log x\wedge d\log y\big).
\end{equation}

\begin{proposition}\label{moving}
In the coordinates of Corollary~\ref{test} one has
\[
 b_*=0,\qquad \rho_d(c_*)=-J(t).
\]
\end{proposition}
\begin{proof}
We give the cochain calculation because a constant lost in integrating a one-form could change a syntomic class. Write \(i\) for the comparison from the rigid Hyodo--Kato complex to the rigid complex of the weak lift, and \(s\) for specialization from the filtered de Rham complex. In the notation of \cite[Section~3.2, following (3.11)]{EY} a cochain has six entries \((u,f,w',x',y',z')\). Its first two are Hyodo--Kato and filtered de Rham cochains. In degree one and twist one the cocycle equations include
\[
 du=df=0,\quad dw'=(1-p^{-1}\varphi)u,\quad
 dx'=Nu,\quad dy'=i(u)-s(f).
\]
For \(\kappa(z/z_0)\) the specialized de Rham entry is \(d\log Z\). This equality holds on forms by pullback of the logarithmic form on the standard pair. The form is exact on the weak lift. As \(i\) is an isomorphism on cohomology here, the class of \(u\) is zero. Subtract a total boundary to set \(u=0\), and then a constant boundary to set \(w'=0\), using \(1-p^{-1}\ne0\) on \(H^0=\Qp\). Now \(x'\) is constant and \(y'=-\log Z+\gamma\) for some constant \(\gamma\). These choices use only degree-zero primitives. They can equally be made in the functorial resolutions of \cite{EY}, with the displayed functions viewed as global zero-cochains.

Let \(P=\kappa(x)\kappa(y)\), and use \(P\) as the first factor of the product in \eqref{cupdiff}. Its degree is two. Write \(u_P,f_P\) for its first two entries. The last factor has \(u=w'=0\). The cup formula of \cite[Section~3.2]{EY} gives first entry zero and the following three degree-two entries in the middle column:
\[
   0,\qquad u_P x',\qquad
   d\log x\wedge d\log y\,(-\log Z+\gamma).
\]
For the last entry the formula is \(y'_P i(u)+s(f_P)y'\), with a plus sign since the first degree is even. The filtered product of three one-forms vanishes on this surface. One may compute the filtered entries on the generic fibre by pullback to ordinary algebraic forms with their degree filtration, then restrict to the weak lift. In twist three the filtered complex in this computation is zero on a surface, as is the logarithmic filtered complex on a smooth proper compactification. Thus this operation does not alter the middle-column calculation. The class of \(i(u_P)\) is represented by \(d\log x\wedge d\log y\). This form is regular at \(v=w=0\), so it has zero double residue. Both undetermined constants disappear after applying \(\rho\).

For precision, the middle-column class is taken in bidegree \((1,2)\) of the spectral sequence used in Proposition~\ref{nearby}. The last cochain \(z'\) of a product lies in column two and does not enter this class. A cocycle with vanishing first column gives the class of its middle column modulo \(d_0\), and this operation commutes with restriction. On the global complex use the representative \((0,b_*,c_*)\). On the chart the operator \(1-p^{-3}\varphi\) has residue multiplier \(1-p^{-1}\ne0\). Consequently two middle-column representatives with zero first entry which differ by \(d_0\) have identical second and third residues. Indeed a possible boundary comes from a class of residue zero, and local \(N\) vanishes. This proves
\(\rho_H(b_*)=0\) and \(\rho_d(c_*)=-J(t)\).
As \(b_*\in\ker(1-p^{-2}\varphi)\), Lemma~\ref{top} proves the first assertion.
\end{proof}

\subsection{The moving coordinate as a period}
The calculation determines an entire germ. The binomial formula from the introduction gives
\[
 D_n=\sum_{j=0}^n\binom nj^2\binom{2j}{j}\binom{2n-2j}{n-j},
 \qquad G(X)=\sum_{n\ge0}D_nX^n .
\]
Their recurrence is recalled in Section~\ref{coleman}.

\begin{proposition}\label{primitive}
For \(|t|_p<1\) one has
\[
 J'(t)=\tfrac12G(t/64),\qquad
 J(t)=\frac12\sum_{n\ge0}\frac{D_n}{64^n(n+1)}t^{n+1}.
\]
For \(0\ne t\in p\Zp\) one has \(v_p(J(t))=v_p(t)\).
\end{proposition}
\begin{proof}
By the branch equation,
\[
 \partial_t\log Z=\frac{1}{Z^{-1}-kZ}
 =\frac{1}{\sqrt{(1-k)^2-2(1+k)t+t^2}},
\]
with initial denominator \(1-k\). The double residue in its expansion against \(d\log x\wedge d\log y\) has rational coefficients integral away from two. Over \(\C\) fix sufficiently small circles \(|v|=|w|=\epsilon\). For sufficiently small \(t\) the indicated branch is single-valued on their product, so the residue is the period of \(\Omega_t\) on this transported torus divided by \((2\pi i)^2\). Indeed the series converges uniformly there and each integral extracts the same rational coefficient as above. The cycle varies continuously, hence gives a flat homology class away from \(t=0\).

The form \((2\pi i)^{-2}\Omega_t\) is the normalized residue form of \cite[Definition~4.3.1 and Section~4.3 immediately before Corollary~4.3.3]{BKV} after the coordinate signs. Its periods are annihilated by the homogeneous operator \cite[(2.2.2)]{BKV}
\[
 t^2(t-4)(t-16)\partial_t^3+
 6t(t^2-15t+32)\partial_t^2+
 (7t^2-68t+64)\partial_t+t-4 .
\]
The coefficient recursion for a holomorphic solution determines every coefficient from the constant since its leading multiplier at step \(n+1\) is \(64(n+1)^3\). After \(t=64X\) this is the Domb recursion \cite[(2), (14)]{Shv}. The initial value is \(1/2\) by Lemma~\ref{top}. This proves the derivative identity in \(\Q[[t]]\). Integration with zero constant proves the asserted formula over \(\Qp\). The series converges throughout the open unit disc. If \(v_p(t)=m\ge1\), every term after \(t/2\) has valuation at least \((n+1)m-v_p(n+1)>m\) for \(n\ge1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{smoothmain}]
Proposition~\ref{lift} supplies the lift. Proposition~\ref{moving} and Proposition~\ref{primitive} give its two asserted coordinates and the same formulas for every other lift with the given open symbol. By Proposition~\ref{nearby} a class on the incidence line has both \(b_*=0\) and \(\rho_d(c_*)=0\). The nonzero value of \(J(t)\) excludes equality, also after multiplying both classes by \(1/2\).
\end{proof}

In particular the regulator belongs to the image of the de Rham connecting map. Under the period map its étale image therefore belongs to the image of the Bloch--Kato exponential by \cite[Proposition~4.13]{NN}. This conclusion uses the vanishing of \(b_*\) for this symbol. The calculation keeps the one-dimensional summand \(\ker(1-p^{-2}\varphi)\) throughout.

\begin{corollary}\label{etale}
Let \(V_t=H^2_{\mathrm{\acute et}}(X_{t,\overline{\Q}_p},\Qp(3))\). The residue defines a Galois quotient \(V_t\to\Qp(1)\). The image of the étale regulator in \(H^1(\Qp,\Qp(1))\) is nonzero and lies in the Bloch--Kato exponential image. This nonvanishing is independent of the value of \(L_3\).
\end{corollary}
\begin{proof}
Before twisting, \((\rho_H,\rho_d)\) defines a nonzero morphism to the filtered module of \(\Qp(-2)\). The Frobenius and monodromy identities are those above Lemma~\ref{top}. Filtration compatibility follows since \(\Fil^3 D_{\dR}=0\) and the target is entirely in filtration two. By the equivalence for semistable representations recalled in \cite[Section~2]{NN}, twisting by three yields the asserted quotient. On the corresponding semistable complex the image of the regulator has representative
\[
                         (0,0,-J(t)).
\]
It is nonzero since \(1-p^{-1}\) is invertible on the first entry of the boundary map. The natural map from semistable extension classes to Galois extension classes is injective in degree one, since a Galois splitting is a morphism of semistable representations. Compatibility of the period map with descent \cite[Theorem~4.8 and Proposition~4.13]{NN} gives the result.
\end{proof}

\subsection{The alternating lift and its three-dimensional summand}
The preceding obstruction is independent of the lift. The dimension of the remaining problem is smaller for the lift coming from the family. Let \(\mathcal G_0=S_4\times\langle j\rangle\) act by permutation of the four signed homogeneous coordinates and inversion. Set
\[
 \chi(\sigma,j^a)=\operatorname{sgn}(\sigma)(-1)^a,\qquad
 e_\chi=\frac1{48}\sum_{\gamma\in\mathcal G_0}\chi(\gamma)\gamma^* .
\]
We use the action on the smooth fibres. It need not preserve the choices of small resolution at zero.

\begin{proposition}\label{alternating}
The restriction of the family lift to \(X_t\) is the unique lift in the \(\chi\)-summand. Its vector \(c_*\) lies in \(e_\chi D_{\dR}\), a space of dimension three containing \(\iota e_\Delta\). On this space the condition \(\rho_d(c_*)=-J(t)\) cuts out an affine plane.
\end{proposition}
\begin{proof}
On the torus the symbol transforms by the determinant of the action on the three-dimensional character lattice, hence by \(\chi\). The same holds for \(\Omega_t\) by the residue formula. Away from \(\lambda=0\) the group acts on the whole compactified family, since permutations and inversion preserve the flag fan. Uniqueness in the support argument of Proposition~\ref{lift} applies on this punctured base as well. Thus the family lift transforms by \(\chi\).

For uniqueness after fixing a \(p\)-adic fibre let \(D\) be its boundary, a union of split rational curves. Remove the nodes from \(D\) and use purity. In degree three and twist three the support terms at the nodes vanish because \(H^{-1}_{\M}(\Qp,\Q(1))=0\). On each punctured component the term is \(H^1_{\M}(-,\Q(2))\), which is the group of the ground field by the projective bundle formula and localization. Thus the group with support embeds in a permutation module on components with constant coefficients. Each component has a stabilizer containing a transposition. For the partitions of type \(2+2\), the two branches are distinguished by which block has the vanishing leading sum, and a transposition within that block preserves the branch. For the other partitions permute two indices of the three-element block. The \(\chi\)-part of this module vanishes. Functoriality of the regulator and of Corollary~\ref{test} places \(c_*\) in the asserted summand.

Here is a dimension calculation. We may work on complex fibres, since the rank of a projector on relative de Rham cohomology is constant on the connected smooth parameter open. The subgroup \(\ker\chi\simeq S_4\) acts symplectically. Its action is faithful since each nonidentity element fixes at most a one-dimensional locus in the torus, as seen on the character lattice. Elements of orders \(2,3,4\) have respectively \(8,6,4\) fixed points. Indeed at a fixed point the tangent eigenvalues are a primitive root of the given order and its inverse by finite-order linearization and preservation of the form. In particular the points are isolated. In the holomorphic Lefschetz formula for the structure sheaf the total is two and the local contributions are \(1/4,1/3,1/2\), respectively. The topological Lefschetz formula then gives
\[
 \dim H^2(X_t,\Q)^{\ker\chi}
     =\frac{22+9\cdot6+8\cdot4+6\cdot2}{24}=5 .
\]

Two independent classes are invariant under the full group. Take the sums of the eight boundary curves from the singleton and triple subsets and of the twelve curves from the pair subsets. Their intersection matrix is
\(\left(\begin{smallmatrix}-16&24\\24&-12\end{smallmatrix}\right)\).
Each curve has square \(-2\) by adjunction. For the off-diagonal count, each pair subset gives two incidences with singletons and two with triples by the flag description. Its two branches also meet each other once in the open orbit of that divisor, at \(a=b=0\) in the chart \(ab=ts\). There are no further intersections, since a flag with extreme blocks of size one on both sides misses the surface. This proves \(\dim e_\chi H^2\le3\).

For the opposite inequality use the correspondence in \cite[Sections~3.3 and 5.2, in particular (5.2.1)]{BKV}. Over a simply connected modular open its pullback sends \(\Omega_t\) to a nonzero multiple of \(dz_1\wedge dz_2\) on a square of elliptic curves. The multiple may vary with \(\tau\). Integrating over the products of the two standard flat one-cycles gives this same multiple times \(1,\tau,\tau^2\). These three functions are linearly independent over the constants. A correspondence induces a map of local systems, so the flat summand containing \(\Omega_t\) has rank at least three.

Finally \(\rho_d(\Omega_t)\ne0\) implies that the \(p^2\)-eigenline in \(D_{\HK}\) lies in the \(\chi\)-summand, since the projector commutes with Frobenius. Poincaré duality pairs that eigenline perfectly with the \(1\)-eigenline, which is therefore in the same summand. This gives \(\iota e_\Delta\in e_\chi D_{\dR}\). The last statement follows since the residue functional is nonzero there.
\end{proof}

\section{The modular image of the three-banana cycle}\label{modular}
We compute the same normalized scalar without using the singular calculation. We first identify the differential with its scale. Then we explain why equality of de Rham classes suffices for the projected family.

\subsection{A differential on a Kuga variety}
Take a component of the full-level modular curve \(Y(N)\) for \(N=6\) or \(36\), over a number field containing the required roots of unity. Let \(\pi:\E\to Y(N)\) be the universal elliptic curve and \(P_N=\E\times_{Y(N)}\E\). Write \(\eps\) for the projector odd in each elliptic factor, alternating for interchange of the factors, and averaged over level translations as in \cite{BK}. The relative degree-two summand is \(\Sym^2R^1\pi_*\), since interchanging two cohomology classes of degree one contributes a minus sign. We use ordinary symmetric products, with \(\omega^2\) represented by \(\omega_1\wedge\omega_2\).

Let \(\Xi\) be the class of \cite[Section~4.1]{BKV} on the smooth family of K3 surfaces over \(t\notin\{0,4,16,\infty\}\). We take the symbol orientation giving residue \(+12\) at the modular cusp below. Put \(\eta_d=\eta(d\tau)\) and
\[
 H=-\left(\frac{\eta_1\eta_3}{\eta_2\eta_6}\right)^6,\qquad
 \varpi=\frac{(\eta_2\eta_6)^4}{(\eta_1\eta_3)^2}.
\]
Use \(t=H\) and the algebraic correspondence \(\Theta^*\) in \cite[Sections~3.3 and 5.2]{BKV} after passing to full level six and restricting to a smooth open. For \(\beta_H=\eps\Theta^*\Xi\) the de Rham input is
\begin{equation}\label{modinput}
 r_{\dR}(\beta_H)= h\,\omega^2d\log q,\qquad h=12\varpi\,DH .
\end{equation}
Indeed the differential of the symbol is \(-\omega_t\wedge d\log t\) in the conventions of \cite[Sections~4.2 and 5.2]{BKV}, and their relative form pulls back to \(-12H\varpi\,\omega^2\). Here \(\omega=2\pi i\,dz\) on the uniformization. This argument also specifies the derivative meant in \cite[Remark~5.2.2]{BKV}. Interpreting the printed \(H^{-1}\) there as the reciprocal inside the derivative would give order two rather than the stated constant \(12\), since \(H=-q^{-1}+O(1)\).

With \(\Gg_4=E_4/240\) we have
\begin{equation}\label{hmod}
 h=24\big(\Gg_4(q)-16\Gg_4(q^2)-9\Gg_4(q^3)+144\Gg_4(q^6)\big).
\end{equation}
For a direct verification the eta quotient criterion gives weights zero and two for \(H,\varpi\) on \(\Gamma_0(6)\), with orders
\[
\begin{array}{c|rrrr}
\text{cusp denominator} & 1&2&3&6\\ \hline
 H&1&-1&1&-1\\
 \varpi&0&1&0&1
\end{array}
\]
in the respective local parameters. Thus \(\varpi DH\) is holomorphic of weight four. Both sides of \eqref{hmod} start with \(12+24q-168q^2+456q^3-1704q^4\). The index is twelve, so the valence bound is four.

\subsection{The Fricke normalization}
Put
\[
 w(\tau)=-1/(6\tau),\qquad
 \xi_D=-\left(\frac{\eta_2\eta_6}{\eta_1\eta_3}\right)^6 .
\]
The transformations of \(\eta\) and \(E_4\) give
\[
 H(w\tau)=64\xi_D(\tau),\qquad
 (h|_4w)(\tau)=\frac{h(w\tau)}{36\tau^4}=96g(\tau).
\]
In the second calculation each \(\Gg_4(q^d)\) contributes \(36d^{-4}\Gg_4(q^{6/d})\).

At level \(36\) the target six-torsion basis can be specified after the cyclic isogeny with kernel generated by \(1/6\). On the uniformization it is
\[
 \C/(\Z+\tau\Z)\longrightarrow\C/(\Z+w(\tau)\Z),
 \qquad z\longmapsto z/\tau .
\]
Indeed the inverse images of the two standard level-six generators admit representatives \(\tau/6,-1/36\). Denote by \(J\) the induced map on both elliptic factors over the map of bases. Relatively \(J^*\omega'=\omega/\tau\), while \(J^*d\log q'=d\log q/(6\tau^2)\). On the three-form the factor is \(1/(6\tau^4)\), six times that of the weight-four slash operator. Define the normalization
\begin{equation}\label{jbeta}
 \beta_D=\tfrac1{48}\eps J^*\beta_H,\qquad
 r_{\dR}(\beta_D)=\tfrac6{48}(h|_4w)\,\omega^2d\log q
                 =12g\,\omega^2d\log q .
\end{equation}
We use \(1/48\) to match the normalization of the analytic amplitude. The scale follows from the pullback on each elliptic factor and on the base, separately.

\subsection{An injective boundary on the family}
Take an unramified place of residue characteristic \(p\nmid N\), with local field \(K\). We allow a finite set of points to be removed from \(Y(N)\), with closures finite étale and disjoint from each other and from the cusps. Denote the resulting smooth base by \(U'\). Assume good extension of the compactified pair with normal crossings boundary. These conditions hold outside finitely many places for a fixed open.

\begin{lemma}\label{inject}
For this pair the boundary
\[
 H^3_{\syn}(P_N|_{U'},3)^\eps
       \longrightarrow H^3_{\dR}((P_N|_{U'})_K)^\eps
\]
is injective.
\end{lemma}
\begin{proof}
In relative cohomology the projector leaves only degree two. Künneth and Leray give
\[
 H^2_{\dR}((P_N|_{U'})_K)^\eps=
 H^0_{\dR}(U'_K,\Sym^2 R^1\pi_{\dR,*})=0.
\]
One can check this over \(\C\) from the field of definition. The fundamental group of \(U'(\C)\) maps onto that of the level curve. The two unipotent matrices with off-diagonal entry \(N\), one upper and one lower triangular, fix distinct lines in the symmetric square. Thus there is no common invariant vector. The same degree-two vanishing holds in rigid cohomology by comparison for the good pair. The kernel of the syntomic boundary is a quotient of this rigid group, by the exact sequence of the cone and strictness of the Hodge filtration. This is the argument of \cite[Propositions~2.6 and 2.9]{BK}. Removing the additional smooth fibres only adds disjoint smooth boundary components away from the Kuga--Sato boundary.
\end{proof}

For \(f=\sum_{d\mid6}b_d\Gg_4(q^d)\), \(b_d\in\Q\), write \(\mathfrak e(f)\) for a motivic Eisenstein class with de Rham form \(f\omega^2d\log q\). To verify existence use the lattice description in \cite[Proposition~3.8]{BK}. Summing the symbols of nonzero six-torsion points gives the Fourier multiplier \(36\mathbf1_{6\mid m,\ 6\mid n}-1\) on \((m+n\tau)^{-4}\). Up to a nonzero scalar the sum is \((6^{-2}-1)E_4(q)\). For the nonzero points of the cyclic subgroup of order \(d\) dual to the \(n\)-coordinate the multiplier is \(d\mathbf1_{d\mid n}-1\). This gives \(dE_4(q^d)-E_4(q)\). Together with the first expression and \(d=2,3,6\), these span the required space. The rational scalars are fixed by the nonzero constant terms in the Tate frame, using the Bernoulli residue formula of \cite[Section~1]{BK}. This construction is available for every \(p\ge5\).

\begin{proposition}\label{transfer}
On the common smooth open at places of good extension of the cycles,
\[
 r_{\syn}(\beta_H)=r_{\syn}(\mathfrak e(h)),\qquad
 r_{\syn}(\beta_D)=r_{\syn}(\mathfrak e(12g)).
\]
For the second identity pull the right hand side to level \(36\) and apply the level-\(36\) projector.
\end{proposition}
\begin{proof}
The de Rham images agree by \eqref{modinput} and \eqref{jbeta}. Compatibility of the syntomic regulator with the boundary \cite[Lemma~2.2]{BK} and Lemma~\ref{inject} give the result. In particular no implication from the vanishing of a complex Abel--Jacobi class on an individual fibre is needed.
\end{proof}

We specify the arithmetic scope of this argument. The class in \cite[Section~4.1]{BKV} is defined over \(\Q\). For an algebraic correspondence first given over \(\C\) it suffices to choose a model over a number field with the indicated cohomological action. Take the closure of the cycle in the relative product over a fixed algebraic open with smooth projective families. Any extra punctures required during the construction can be filled in for the cohomological equality. The kernel of restriction in degree three comes from \(H^1\) of the missing fibres by Gysin, and its projected part is zero. Spread the correspondence to a connected smooth parameter space of finite type over \(\overline{\Q}\) with the two families fixed, shrinking the parameter space as needed. Its action on the class in question is constant on complex fibres by Betti comparison and homotopy of the inclusions into the product. An algebraic parameter therefore gives a correspondence with the same de Rham action. This argument chooses a model and makes no assertion of uniqueness in Chow.

The families, correspondences and finite representatives of the higher cycles spread over a localization of the ring of integers. Proper incidence with faces and the identities of boundaries persist outside finitely many places. The same applies to the compactified pairs. We do not determine that finite exceptional set. For an integral section of the smooth open the class equality in Proposition~\ref{transfer} pulls back by functoriality. A formula in coordinates of an individual fibre additionally requires a compatible lift of Frobenius.

\subsection{An absolute comparison on smooth fibres}
There is a useful strengthening when the goal is equality of arithmetic syntomic classes. Write \(r_{\rm abs}\) for the regulator over a \(p\)-adic field defined by the ring spectrum of \cite{DN}. Here the target is the arithmetic syntomic cohomology of \cite{NN}. Evaluation of an ordinary rigid syntomic pair at the boundary is a separate question.

Let \(S\) be a common smooth level-\(36\) base of definition of the cycles and correspondences, over a number field. In the Domb coordinate the base map to the pencil is \(t=64\xi_D\). Use the correspondence of \eqref{jbeta} including its sign and normalization, followed by projection on the target. Denote its action on the \(\chi\)-summand by \(C_D\).

\begin{proposition}\label{absolute}
Let \(s\in S(L)\) for a finite extension \(L/\Qp\) containing the chosen field of definition at a place above \(p\). On the indicated fibre, \(C_D\) induces an isomorphism
\[
 e_\chi H^3_{\rm syn}(X_{t(s)},3)
     \xrightarrow{\ \sim\ }
 \eps H^3_{\rm syn}((P_{36})_s,3)
\]
in arithmetic syntomic cohomology. Under this isomorphism the regulator of the alternating lift maps to \(r_{\rm abs}(\eps\,\mathrm e(12g)|_s)\), with the pullback from level six understood. This comparison requires no integral extension of the point \(s\) in the chosen open.
\end{proposition}
\begin{proof}
Use the lift over \(\Q\) with the specified torus symbol. Over the smooth rational parameter open it already transforms by \(\chi\), by the same support argument as in Proposition~\ref{lift}, now with \(t\) in place of \(\lambda\). Alternatively one can first apply \(e_\chi\) to this lift. It has the indicated differential since the form transforms by \(\chi\). On each smooth fibre it gives the unique alternating lift by Proposition~\ref{alternating}.

The families are smooth projective over \(S\). On the target the projected geometric cohomology in degrees \(0,1,2\) of the total family vanishes. Indeed the only relative term is in degree two, and the invariants of the symmetric square are zero by the monodromy argument in Lemma~\ref{inject}. The same argument works for étale cohomology by comparison after an embedding into \(\C\). In the syntomic descent spectral sequence of \cite[Theorem~4.8]{NN}, the projected degree-three group therefore injects into the filtered de Rham group in degree three. Explicitly the only term is in bidegree \((0,3)\), and a morphism from the unit in the category of potentially semistable representations is detected by its filtered de Rham realization. Equality of the projected de Rham classes in \eqref{jbeta} now gives equality of the two arithmetic syntomic regulators over \(S_L\). This uses the compatibility with algebraic correspondences of the monoidal realization in \cite[Section~5]{DN}. Restrict this equality to \(s\).

It remains to see why this detects the full alternating class. On geometric degree two the source local system has rank three by Proposition~\ref{alternating}. The target has rank three and is irreducible, since the standard level monodromy is Zariski dense in \(\mathrm{SL}_2\) and its symmetric square is irreducible. The algebraic correspondence is nonzero on the holomorphic form by \eqref{jbeta}. It is therefore an isomorphism on these local systems, hence also on the geometric étale cohomology of the two fibres with its Galois action. In all other degrees the two projected geometric cohomologies vanish. Applying the same descent spectral sequence to the fibres proves the isomorphism, since only bidegree \((1,2)\) contributes.
\end{proof}

In particular, if \(t(s)=-\ell^2\) as above, this determines the alternating class after extension to \(L\) by an Eisenstein class. Restriction to a finite extension is injective here by finite étale trace with rational coefficients. The statement uses a point of \(S\), and does not assert extension of the correspondence to the special fibre of a semistable model.

\section{A primitive of negative weight}\label{negative}
We determine the constant missed by the local third-order equation. Over the ordinary tower of trivializations let \((\omega,u)\) be the basis of \(R^1\pi_*\) with Kodaira--Spencer form \(\kappa\) of expansion \(d\log q\). In the Dwork splitting of \cite[Section~4.3]{BK},
\[
 \nabla\omega=u\kappa,\qquad \nabla u=0,\qquad
 \Phi\omega=p\omega,\qquad \Phi u=u .
\]
At Tate the parameter goes to \(q^p\), so \(\Phi\kappa=p\kappa\). We use the cohomological symmetric square twisted by three, identified by polarization with the dual convention of \cite{BK}. We suppress the Tate generator in the formulas. The regulator of \(\mathfrak e(f)\) is represented by a pair \((\alpha_f,\nu_f)\) with \(\nu_f=f\omega^2\kappa\), and
\begin{equation}\label{conn}
 \nabla\alpha_f=(1-p^{-3}\Phi)\nu_f=(f-Vf)\omega^2\kappa .
\end{equation}
The last equality is on expansions. The level data for \(f\) are diamond invariant and the coefficients rational. The factor \(p^3\) from \(\omega^2\kappa\) cancels the twist. Existence and the characterization of this pair follow from \cite[Proposition~4.1, Theorem~5.11 and Appendix~A]{BK}.

\begin{theorem}\label{negativeformula}
For \(f=\sum_{d\mid6}b_d\Gg_4(q^d)\) write \(f_n=[q^n]f\), with \(f_{n/p}=0\) for \(p\nmid n\). Then
\begin{align}
 \alpha_f&=D^2Z_f\,\omega^2-2DZ_f\,\omega u+2Z_f\,u^2,\notag\\
 Z_f&=\frac{L_3}{2}\sum_{d\mid6}\frac{b_d}{d^3}
       +\sum_{n\ge1}\frac{f_n-f_{n/p}}{n^3}q^n .\label{negativez}
\end{align}
\end{theorem}
\begin{proof}
If the three coefficients are \(A_0,B_0,C_0\), then \eqref{conn} gives
\[
 DA_0=f-Vf,\qquad DB_0=-2A_0,\qquad DC_0=-B_0 .
\]
Thus \(Z=C_0/2\) satisfies \(D^3Z=f-Vf\). This determines every nonconstant coefficient. Because \(C_0\) multiplies \(u^2\), descent requires that \(Z\) have Katz weight \(-2\) for the action of \(\Zp^\times\).

For even \(k\ge4\) use
\[
 \Gg_k(q)=\tfrac12\zeta(1-k)+\sum_{n\ge1}\sigma_{k-1}(n)q^n.
\]
Take \(k_j=(p-1)p^j-2\), \(j\ge1\), and form
\[
 Z_j=\sum_{d\mid6}\frac{b_d}{d^3}
  \left(\Gg_{k_j}(q^d)-p^{k_j-1}\Gg_{k_j}(q^{pd})\right).
\]
These are Katz forms of weight \(k_j\). The operator \(V\) here is the quotient by the canonical subgroup with induced trivialization. The constant converges to that in \eqref{negativez} by Kubota--Leopoldt interpolation \cite{KL}, since \(\omega_{\rm T}^{k_j}=\omega_{\rm T}^{-2}\). For each \(d\), the coefficient of \(q^{dm}\) inside parentheses is
\[
 \sum_{\substack{a\mid m\\p\nmid a}} a^{k_j-1}
 \equiv\sum_{\substack{a\mid m\\p\nmid a}}a^{-3}
 =m^{-3}\big(\sigma_3(m)-\sigma_3(m/p)\big)\pmod{p^{j+1}}.
\]
The congruence is uniform in \(m\), since each \(a^{(p-1)p^j}\) is one to this precision on the units. Thus all coefficients converge uniformly, after clearing any fixed denominators from the \(b_d\). The expansion principle over the rings modulo \(p^a\) in \cite[Section~4.2]{BK} and completeness give a limit of weight \(-2\). In applying the principle one works on the arithmetic component with its chosen trivialization, or componentwise after an unramified extension.

The difference from \(C_0/2\) has constant expansion. Injectivity for generalized Katz forms identifies it with the constant function. A constant function of weight \(-2\) is zero, since each \(a\in\Zp^\times\) both fixes it and multiplies it by \(a^{-2}\). At full level the parameter is \(q^{1/N}\) and \(D=N^{-1}q^{1/N}d/d(q^{1/N})\). The differential equation excludes any additional fractional powers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{modmain}]
In increasing order of divisors \(1,2,3,6\), the two rows in \eqref{negativez} give
\[
\begin{array}{c|c|r|r}
 f &(b_1,b_2,b_3,b_6)&\sum b_d/d^3 &[q^0]\,2Z_f\\ \hline
 h&24(1,-16,-9,144)&-16&-16L_3\\
 12g&12(1,-1,-9,9)&7&7L_3
\end{array}
\]
For \(12g\) the positive part of \(2Z_f\) is \(24(E-p^{-3}VE)\). Proposition~\ref{transfer} supplies the cycle comparison. At the other cusp the negative of \(2Z_h\) has constant \(16L_3\), with the primitive sign of \cite[Theorem~5.3.1]{BKV}. The constant of \(h\) cancels in \eqref{conn}, while the de Rham form retains its residue.
\end{proof}

\begin{corollary}\label{tower}
For either row, as functions on the ordinary tower,
\[
 2Z_f\equiv 2\sum_{d\mid6}\frac{b_d}{d^3}\Gg_{k_j}(q^d)
                      \pmod{p^{j+1}}\qquad(j\ge1).
\]
\end{corollary}
\begin{proof}
The Eisenstein series are \(p\)-integral by von Staudt--Clausen, since \(p-1\nmid k_j\) and \(p\nmid k_j\). Hence the \(V\)-term in \(Z_j\) vanishes at this precision. For the constant term, the measure on \(\Zp\) of masses \((-1)^{a-1}/2\) on \(a+p^r\Zp\), \(1\le a\le p^r\), has exponential moment series \(e^t/(1+e^t)\) by finite geometric summation. Its odd positive moment \(m\) on the units is \((1-p^m)(1-2^{m+1})\zeta(-m)\). At \(m=k_j-1\) the integrand is congruent to \(x^{-3}\) and \(1-2^{m+1}\) is congruent to \(3/4\), modulo \(p^{j+1}\). Compare with all later weights and pass to the limit. The positive coefficients were estimated in the proof of Theorem~\ref{negativeformula}. Apply the expansion principle.
\end{proof}

\section{The Domb period and the Coleman value}\label{coleman}
We record exactly which analytic operations recover the scalar in the two theorems. With the convention of \cite{BKV} the three-loop integral in space-time dimension two is
\[
 I(t)=\int_{\R_{>0}^3}
 \frac{dx\,dy\,dz}{xyz((1+x+y+z)(1+x^{-1}+y^{-1}+z^{-1})-t)}.
\]
The substitution of all three coordinates by their negatives gives the signed torus equations used above. Multiplication by \(-1\) in a unit entry contributes only torsion to the rational symbol.

Let \(G(X)=\sum_{n\ge0}D_nX^n\) and \(W(X)=\sum_{n\ge0}W_nX^n\) be the Domb series and its companion. Their coefficients solve
\[
 (n+1)^3Y_{n+1}=2(2n+1)(5n^2+5n+2)Y_n-64n^3Y_{n-1}
 \quad(n\ge1)
\]
with initial values \((1,4)\) and \((0,1)\), respectively. The Picard--Fuchs equation and \(I(0)\) in \cite[Sections~2 and 7.2]{BKV} give
\(I(64X)=7\zeta(3)G(X)-24W(X)\). See also \cite{PG15,PG16} for the distinction between this solution and the central-binomial transform of the same differential equation.
By \cite[Proposition~3.1]{Shv} the quotient \(W(\xi_D)/G(\xi_D)\) equals \(-E\). Thus
\begin{align*}
 I(64\xi_D)/G(\xi_D)&=7\zeta(3)+24E(q),\\
 [u^2]\alpha&=7L_3+24\big(E(q)-p^{-3}E(q^p)\big).
\end{align*}
The first equality is one of complex germs. The second is a Tate expansion converging on \(|q|_p<1\), by the unit-divisor sums of Theorem~\ref{negativeformula}. At ordinary points of good reduction one can use Corollary~\ref{tower} with an integral trivialization. Substitution of a parameter of norm one in the displayed series need not converge.

\begin{corollary}\label{recovery}
For \(q\) in the open \(p\)-adic unit disc set \(A_2(q)=[\omega^2]\alpha(q)\). Then
\begin{align*}
 J(64\xi_D(q))&=-32D^2E(q),\\
 A_2(q)&=-\tfrac38\big(J(64\xi_D(q))-p^{-1}J(64\xi_D(q^p))\big).
\end{align*}
If \(64\xi_D(q)=-\ell^2\) as in Theorem~\ref{smoothmain}, the de Rham residue for the unscaled symbol is
\begin{equation}\label{recoverformula}
 \rho_d(c_*)=\frac83\sum_{j\ge0}p^{-j}A_2(q^{p^j}).
\end{equation}
\end{corollary}
\begin{proof}
Put \(A=(\eta_1\eta_3)^4/(\eta_2\eta_6)^2=G(\xi_D)\) by \cite[(15)--(16)]{Shv}. The eta transformation gives
\(\varpi(w\tau)=-3\tau^2A(\tau)/4\). Using \(H(w\tau)=64\xi_D(\tau)\) and the transformation of \(h\) in Section~\ref{modular} gives \(g=-A D\xi_D\). By Proposition~\ref{primitive},
\[
 D\big(J(64\xi_D)\big)=32G(\xi_D)D\xi_D=-32g.
\]
The primitive with zero constant is \(-32D^2E\). Differentiating \eqref{Domb} twice in the coefficient \(\RR\) gives \(A_2=12(D^2E-p^{-1}VD^2E)\). This proves both identities. They hold first as formal identities. The integral series \(64\xi_D=-64q+O(q^2)\) has integral inverse over \(\Zp\) since \(p\ge5\), and the series in question converge for \(|q|_p<1\). Finally
\(p^{-j}J(64\xi_D(q^{p^j}))\to0\)
by the linear leading term and the growth of \(p^jv_p(q)\). Telescoping proves \eqref{recoverformula} using Theorem~\ref{smoothmain}.
\end{proof}

In particular the operation that recovers the residue uses the \(p\)-depletion with exponent one at the \(\omega^2\) entry. The \(u^2\) entry in \eqref{Domb} uses exponent three. The power substitutions in \eqref{recoverformula} are performed on the expansion itself. No extension of a class from the good ordinary locus to individual Tate fibres is invoked.

\begin{proposition}\label{exponential}
The formal series \(\mathcal U_{\rm mult}(t)=\exp(-J(t))\) lies in \(1+t\Z[1/2][[t]]\). In the Domb parameter one has
\begin{equation}\label{integralproduct}
 \mathcal U_{\rm mult}(64\xi_D(q))=
 \prod_{d\ge1}\left(\frac{1+q^d}{1-q^d}\right)^{16d^2}
               \left(\frac{1-q^{3d}}{1+q^{3d}}\right)^{48d^2}.
\end{equation}
For \(p\ge5\) it induces an isometric bijection \(p\Zp\to1+p\Zp\). In the coordinates of Theorem~\ref{smoothmain} the value \(\exp(\rho_d(c_*))\) recovers \(t=-\ell^2\) uniquely. The sign of \(\ell\) remains undetermined.
\end{proposition}
\begin{proof}
Set \(a_m=\mathbf1_{2\nmid m}(1-9\mathbf1_{3\mid m})\). The Fourier expansion of \(g\) gives \([q^n]g=\sum_{dm=n}d^3a_m\). By Corollary~\ref{recovery},
\[
 -J(64\xi_D(q))=32\sum_{d\ge1}d^2\sum_{m\ge1}\frac{a_m}{m}q^{dm}.
\]
The inner generating function is
\(\frac12\log((1+x)/(1-x))-\frac32\log((1+x^3)/(1-x^3))\)
at \(x=q^d\). Formal exponentiation proves \eqref{integralproduct}. Only finitely many factors contribute to each coefficient, and the inverse of \(64\xi_D(q)=-64q+O(q^2)\) is integral over \(\Z[1/2]\). Thus \(\mathcal U_{\rm mult}(t)-1=-t/2+O(t^2)\) and its compositional inverse both have coefficients in that ring. They converge on the open unit disc at every odd prime. For \(t_1,t_2\in p\Zp\) the divided difference is \(-1/2\bmod p\), proving the isometry. On this smaller disc the ordinary \(p\)-adic exponential of \(-J(t)\) converges by Proposition~\ref{primitive} and agrees with the formal composite.
\end{proof}

This is an assertion about a unit in a power series ring. It gives no algebraic unit on the global pencil. For comparison put \(B(t)=J(t)-p^{-1}J(t^p)\). The identity
\[
 pB(t)=\log\!\left(\mathcal U_{\rm mult}(t^p)/\mathcal U_{\rm mult}(t)^p\right)
\]
already proves \(B\in t\Zp[[t]]\), since the quotient is one modulo \(p\) and \(v_p(p^k/k)\ge1\) for \(k\ge1\). The stronger estimate \([t^{mp^s}]B\in p^{2s}\Zp\) for \(m,s\ge1\) follows from the opposite-cusp calculation in \cite{PG19}. It uses the substitution \(t\mapsto t^p\) in the physical parameter, whereas \eqref{recoverformula} uses \(q\mapsto q^p\) in the modular parameter.

The next comparison isolates the field constant. We recall the analytic calculation of \cite{PG18} to specify precisely the continuation used here.
\begin{proposition}\label{mobius}
With \(a_n\) as above, let \(\mu\) denote the Möbius function. The germ
\[
 F(q)=\sum_{r\ge1}\mu(r)E(q^r)
 =\Li_3(q)-\tfrac18\Li_3(q^2)-\tfrac13\Li_3(q^3)+\tfrac1{24}\Li_3(q^6)
\]
satisfies
\[
 12\lim_{q\to1^-}F(q)=7\zeta(3),\qquad
 12\lim_{q\to1}'(F^{\rm Col}(q)-p^{-3}F^{\rm Col}(q^p))=7L_3 .
\]
The second value is the normalized incidence coordinate of Theorem~\ref{main} and the constant in \eqref{Domb}.
\end{proposition}
\begin{proof}
One has \([q^n]E=\sum_{d\mid n} a_d/d^3\), so inversion gives \(\sum_{n\ge1}a_nq^n/n^3\). The real limit follows by absolute convergence. For the second limit fix a branch of the logarithm on \(\C_p\) and use Coleman's continuation of the four trilogarithms. The domain for the difference is \(\PP^1(\C_p)\setminus(\{\infty\}\cup\mu_{6p})\), where \(\mu_{6p}\) denotes the roots of unity of order dividing \(6p\). The prime restricts the limit to sequences generating together an extension of \(\Qp\) of finite ramification index. Taking the powers \(1,2,3,6,p,2p,3p,6p\) preserves this condition and avoids the singular point. By \cite[Chapter~VII]{Col} and \cite[Notation~2.12 and Example~2.19]{Fur} the individual limit is \((1-p^{-3})^{-1}L_3\), independent of the branch. The difference cancels this Euler denominator and the coefficients sum to \(7/12\).
\end{proof}

In the open unit disc \eqref{Domb} also gives
\[
 F(q)-p^{-3}F(q^p)=
 \frac1{24}\sum_{r\ge1}\mu(r)\big(\RR(q^r)-\RR(0)\big).
\]
Subtracting the constant ensures convergence. No sequence in the open unit disc approaches one. In Proposition~\ref{mobius} the four polylogarithms are continued before taking the limit.

\section{Restriction to a tube and the full vector}\label{tube}
The double residue used only the open symbol. To compute the other two entries we use the lift on the total space. The base for the comparison is the open \(p\)-adic disc in the \(\lambda\)-coordinate. Its origin has a proper reducible fibre, and the total space over the disc is smooth. In this section \(K=\Qp\) and \(p\ge5\).

\subsection{An integral neighbourhood}
Let \(\mathcal Y\) denote the total space over
\(\Zp[\lambda,((\lambda^2+4)(\lambda^2+16))^{-1}]\)
obtained by the modifications in Section~\ref{semistable}. Write \(D_c\) for its divisor at \(\lambda=0\) over \(\Zp\) and \(D_I\) for the nonempty intersections of its components. By the charts of Lemma~\ref{pair} the total space is smooth at this divisor, and the \(D_I\) are smooth and proper over \(\Zp\).

\begin{lemma}\label{compacty}
The scheme \(\mathcal Y\) has a smooth proper compactification over \(\Zp\) with relative simple normal crossings boundary. There is a class on \(\mathcal Y\) obtained by base change from the lift of Proposition~\ref{lift}.
\end{lemma}
\begin{proof}
First make the modifications over \(R=\Z[1/6]\) on the full parameter open obtained by inverting \((\lambda^2+4)(\lambda^2+16)\). The centres above zero do not change the family away from zero. The regularity check below and Lemma~\ref{pair} apply over this open. The boundary fields and the residue computation of Proposition~\ref{lift} are unchanged, so the lift exists on this open over \(R\). We base change that lift to \(\Zp\). In particular we do not use vanishing of \(H^1_{\M}(\Qp,\Q(2))\).

Use the closure over \(\PP^1_\lambda\). At finite nonzero parameter the boundary-orbit calculation of Lemma~\ref{compact} applies. At a point with local equation \(ab=ts\) the parameter \(t\) is a unit there. In the torus, with signed homogeneous coordinates \(u_i\), differentiate
\((\sum u_i)(\sum u_i^{-1})\) in logarithmic coordinates. At nonzero critical value, the squares \(u_i^2\) coincide. The critical values are \(4,16\). For signs \(\epsilon_i\) let \(s=\sum_i\epsilon_i\ne0\). The quadratic term, modulo the common scaling direction, is
\(s\sum_i\epsilon_i h_i^2-(\sum_i\epsilon_i h_i)^2\).
Its matrix after setting \(h_0=0\) has determinant \(s^2\prod_i\epsilon_i\), a unit. Thus each missing finite fibre has only ordinary double points, with disjoint critical loci finite étale over \(\Zp\). The total space there is smooth since \(2\lambda\) is a unit. Blowing up those loci makes the reduced boundary normal crossings, as the projectivized tangent conic is smooth.

At infinity put \(r=1/\lambda\). Near an orbit of codimension \(j\) the equation after absorbing units is
\[
 s_1\cdots s_j=r^2 U.
\]
Here \(s_i\) are toric boundary coordinates. For \(j=3\) the factor \(U\) is a unit, and for \(j=2\) it is a unit or an independent smooth coordinate. This follows from the two extreme blocks of the flag as in Lemma~\ref{compact}. For \(j=1\) the total space and the reduced boundary are already smooth. For \(j=2,3\) blow up the reduced components over infinity in a fixed order, each twice, using its strict transform the second time. Locally the first centre is \((s_1,r)\). In the chart \(s_1=rb\) one has
\(b\prod_{i>1}s_i=rU\).
The second centre is \((b,r)\). If \(U\) is a unit the centre is Cartier and the boundary is already normal crossings. Otherwise \(j=2\), and the two charts \(b=rc\) and \(r=bc\) give respectively \(U=cs_2\) and \(s_2=cU\), with boundary \(r=0\) and \(bc=0\). No subsequent strict transform of another original component occurs in this chart. In the chart \(r=s_1a\) the equation is
\(\prod_{i>1}s_i=s_1 a^2U\).
For \(j=2\) this is smooth with boundary \(s_1a=0\). For \(j=3\) it is \(s_2s_3=s_1a^2\) after rescaling. Blow up \((s_2,a)\). The chart \(a=s_2b\) has \(s_3=s_1s_2b^2\) with boundary \(s_1s_2b=0\). In the chart \(s_2=ab\) one has \(bs_3=s_1a\), and blowing up \((b,a)\) gives \(s_1=cs_3\) or \(s_3=cs_1\); the reduced boundary is again a union of coordinate hyperplanes. This lists the nontrivial charts. All centres are closures of the corresponding generic components over the original toric divisors. No modification over a missing fibre changes the chosen open.
\end{proof}

\subsection{A calculation on the disc}
Let \(T\) be the tube of the special fibre of \(D_c\) inside the generic fibre of the completion of \(\mathcal Y\). Thus \(T\) is the inverse image of \(|\lambda|_p<1\) by properness over the parameter open. Use the arithmetic analytic syntomic complex of Colmez and Nizio\l{} \cite[Section~4]{CN}. In its Bloch--Kato presentation put
\[
 K_T=R\Gamma_{\HK}(T),\qquad A_T=R\Gamma_{\dR}(T),\qquad
 B_T=[K_T]^{N=0,\ \varphi=p^3}.
\]
The brackets mean the derived simultaneous conditions, using three columns as in \eqref{stcomplex} without the de Rham entry. The comparison of \cite[Proposition~4.32]{CN} gives
\begin{equation}\label{tubefib}
 R\Gamma_{\rm syn}(T,3)
   \simeq \operatorname{fib}\big(B_T\longrightarrow A_T/F^3\big).
\end{equation}
Here \(F\) is the filtration by form degree. We use the homotopy fibre convention in which a primitive \(y\) satisfies \(dy=i(u)-f\) for filtered entry \(f\), as in Proposition~\ref{moving}.

\begin{lemma}\label{disklemma}
In degrees two and three \(B_T\) is acyclic. Thus the de Rham connecting map
\[
 H^2(A_T/F^3)\longrightarrow H^3_{\rm syn}(T,3)
\]
is an isomorphism. This also holds for the total complex of the diagram of the proper smooth \(D_{I,K}\).
\end{lemma}
\begin{proof}
Cover \(T\) by the tubes of the individual components. Their multiple intersections \(T_I\) are the tubes of the \(D_{I,\F_p}\). The inclusion \(D_{I,K}^{\rm an}\to T_I\) induces an isomorphism on unfiltered de Rham and on Hyodo--Kato cohomology. We recall the local argument to distinguish this assertion from one about the filtered complexes. On a smooth affine formal chart of \(D_I\), the tube is locally a product with open unit balls in the normal parameters. Indeed étale coordinates for the smooth closed pair identify the formal completion along the stratum with that of its normal coordinate space locally, by formal étaleness. Integrating power series on smaller closed balls contracts the extra de Rham variables.

For Hyodo--Kato cohomology exhaust the balls by closed balls of radii \(|p|^{1/n}\), \(n\ge1\). For any two successive radii make a finite Galois extension over which both are radii of field elements. The products with the two closed balls then have smooth formal models. The Hyodo--Kato map for each such model becomes a quasi-isomorphism after extension to that field \cite[(4.9)--(4.12), Proposition~4.11]{CN}. Restriction from the larger ball to the smaller one kills on cohomology the complement of pullback from the zero section. This follows on the de Rham side by the same integration, since the ratio of radii is strictly less than one. The assertion descends by finite étale descent for the analytic Hyodo--Kato complex and exactness of finite group invariants over \(\Qp\). Thus the complementary inverse system is pro-zero. Derived passage to the union and descent on charts give the assertion. In this argument all contractions use strictly smaller radii, avoiding any assertion of a Poincaré lemma on a closed ball of fixed radius.

Restriction is compatible with intersections. We therefore compute \(K_T\) by the alternating strata complex of the \(D_{I,K}\). The strata are split Tate and have no odd-degree cohomology. In degrees at most three only the eigenvalues \(1,p\) can occur, since the terms of total degree at most three involve only strata cohomology in degrees zero and two. The operators \(1-p^{-3}\varphi\) and \(1-p^{-2}\varphi\) are consequently invertible in these degrees. Compute first along the two Frobenius arrows in the double complex for \(B_T\) to get the required vanishing. Now apply \eqref{tubefib}.
\end{proof}

\begin{lemma}\label{functor}
The regulator of the total lift defines a class on \(T\). Under the inverse of the map in Lemma~\ref{disklemma} write \(P\in H^2(A_T/F^3)\) for this class. It has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In the exact sequence for \(F^3 A_T\) the differential of a representative of \(P\) is
\[
                      -d\log x\wedge d\log y\wedge d\log z .
\]
The right side is the restriction of a regular three-form on the total open.
\item For \(v_p(\ell)=1\) its restriction to \(X_{-\ell^2}\) is \(c_*\) for the family lift.
\item On the diagram \(D_{I,K}\) the restriction is the incidence class with coefficient \(-14(1-p^{-3})^{-1}L_3\).
\end{enumerate}
\end{lemma}
\begin{proof}
We give the identifications of the maps in this argument. Apply arithmetic syntomic cohomology first on \(\mathcal Y_K\). By Lemma~\ref{compacty} it can be computed by the log crystalline syntomic complex of its proper pair \cite[Sections~3.2 and 3.3]{NN}. Restrict this complex to the formal open, forgetting the horizontal boundary there. The defining filtered crystalline Frobenius fibre on that open maps to analytic syntomic cohomology by \cite[Section~4.1 and Corollary~4.36]{CN}. Then restrict to \(T\). All these maps are pullbacks. In particular their composites to the proper models at \(\lambda=\ell\) and to the smooth proper strata at zero are the usual algebraic restriction maps followed by the same model comparisons. For this, the embeddings of those models into the open extend to maps to the proper pair, with the vertical log structures on the sources. On a proper model the crystalline complexes of the algebraic scheme and its formal completion use the same reductions modulo \(p^n\). The maps to de Rham quotients are the functorial maps of \cite[Corollary~2.4]{NN} and \cite[Proposition~4.5]{CN}. Hence the de Rham connecting maps agree too. These comparisons apply to the strata diagram term by term and commute with the alternating differential. No comparison with a compactification of \(T\) is required.

In \eqref{tubefib} the comparison to the filtered de Rham entry is the map of fibres over \(A_T/F^3\) induced by \(B_T\to A_T\). Indeed the local comparison in \cite[(4.33)]{CN} uses the crystalline map to de Rham cohomology and its quotient by \(F^3\). With zero \(B_T\) entry a representative of the connecting image therefore has filtered entry \(-dy\), where \(y\) lifts the truncated cocycle. The filtered entry for the regulator is the indicated product of logarithmic differentials by restriction to the torus. It extends regularly since on a smooth threefold \(H^3(F^3)\) consists of global three-forms, with no boundaries in this degree. This proves (i). On the smooth proper fibres the de Rham connecting map sends \(c\) to \((0,0,c)\) in our sign convention. It is injective by Corollary~\ref{test}. This proves (ii).

For (iii) use descent on the proper central diagram and Proposition~\ref{lift}. We recall why the point normalization in Lemma~\ref{fieldlemma} also computes the arithmetic class here. For the point the Frobenius entry and the de Rham comparison entry have common boundary
\[
                x\longmapsto ((1-p^{-3})x,x).
\]
This is the cone with map \((x,y)\mapsto ((1-p^{-3}\varphi)x,x-y)\) in \cite[Remark~5.8]{Tam}, after dropping the monodromy entry, which contributes nothing on the point in this twist. The maps from the de Rham quotient to the rigid and arithmetic syntomic groups both give the Bloch--Kato exponential on the point after passage to Galois cohomology by \cite[Corollary~5.19 and its proof]{Tam} and \cite[Proposition~4.13]{NN}. Both Chern characters give the étale Chern character there. The field element extends over \(\Zp\), and the arithmetic map to Galois extensions is injective. Thus a raw coordinate \(L_3\) is represented with zero first entry by the de Rham coordinate \(-(1-p^{-3})^{-1}L_3\). Naturality with respect to the two connecting maps now gives (iii). There is no Koszul sign from crossing two incidence degrees.
\end{proof}

\subsection{The logarithmic frame}
Let \(\pi\) denote projection to the \(\lambda\)-disc. Write \(\mathcal H\) for the second relative de Rham bundle with logarithmic forms on the source along \(D_c\) and on the base along zero. Put
\[
 \mathcal L=\frac{L_3}{1-p^{-3}},\qquad
 t=-\lambda^2=64\xi_D(q),\qquad
 e_0=\frac{2[\Omega_t]}{G(t/64)},\quad
 e_1=\nabla_D e_0,\quad e_2=-\tfrac23\nabla_D e_1 .
\]
The vector field \(D=q\partial_q\) lifts to a logarithmic vector field with leading term \((\lambda/2)\partial_\lambda\). The inverse series for \(q\) converges on the whole disc. The denominator of \(e_0\) is a unit there.

\begin{lemma}\label{resconn}
The three sections form a frame of the alternating summand with
\[
 \nabla_D e_2=0,\qquad e_2(0)=e_\Delta ,
\]
where the last class is represented in the limiting de Rham complex by constants on triple intersections, evaluating to one on the oriented suspension.
\end{lemma}
\begin{proof}
Recall first why the required extension is defined. The relative logarithmic complex of our proper semistable family gives the canonical extension with nilpotent residue \(R_\lambda\) by Steenbrink's theorem \cite{Steen}. The local freeness, compatibility with the central fibre, and nilpotence here are algebraic statements in characteristic zero. They follow over \(\Q\) by base change to \(\C\), and hence over \(K\) by extension and proper analytic comparison. The residue form extends as a relative logarithmic two-form. At the ends this follows at the generic point by solving for the transverse coordinate. At a general point of a line the equation is \(ab=-\lambda^2\) with a third parameter \(h\) along the line. The form there is a regular multiple of \(d\log a\wedge dh\) after pullback to the modification. This suffices in codimension one since the logarithmic bundle is locally free and the total space regular.

Over the complex punctured disc the three period functions of \(\Omega_t\) span \(G(t/64)\) times the polynomials of degree at most two in \(\tau\). Indeed the correspondence in the proof of Proposition~\ref{alternating} gives \(\varpi\) times the three elliptic products, up to a common constant. The substitution \(w\tau=-1/(6\tau)\) and the transformation of \(\varpi\) in Corollary~\ref{recovery} give the stated span. Thus \(\nabla_D^3 e_0=0\). This identity descends through the rational series at the cusp and holds throughout the analytic disc. It also shows independence on the punctured disc near zero by the nonzero Wronskian.

We compute the scale of \(R_\lambda^2\) directly. Resolve the restriction of the relative logarithmic complex to the central fibre by its alternating restrictions to strata. This is exact term by term by local freeness and the coordinate normal crossings equations. The residue is the connecting morphism from the sequence obtained by wedging with \(\theta=d\log\lambda\) in the absolute logarithmic complex. Its square on a global relative top form is the cochain of ordered double residues. Here are the signs. Near an ordered triple write \(\lambda=s_0s_1s_2\), absorbing a unit, and \(A_i=d\log s_i\). Lift the form on each component by eliminating its own \(A_i\). These lifts are intrinsic, being characterized by zero residue along that component. For \(A_1\wedge A_2\) the three lifts are
\[
 A_1\wedge A_2,\quad A_2\wedge A_0,\quad A_0\wedge A_1.
\]
They are closed on restriction, since the log forms with this residue zero come from the component with its double curves marked. With total differential \(\delta+(-1)^r d\) in incidence degree \(r\), the inclusion from the shifted complex is \((-1)^r\theta\wedge\). The first boundary on \(01,12,02\) is represented by \(A_2,A_0,-A_1\), respectively. These are the intrinsic logarithmic one-forms of the double curves, obtained by ordinary residue and closed there. Their alternating sum at the triple point is \(\theta\). For a general coefficient only its value at the point occurs after the second boundary. This proves the cochain assertion.

Orient the suspension by the first cone on \(x,z,y,x\) minus the second. At \((1,1,-1)\) the order of the face on the first cone is \(Y_1,E_y,E_x\), so the order of the transverse coordinates on the end surface is \(w=1-y,v=1-x\). The form \(2\Omega_0\) on this surface is \(2\,dv\wedge dw/(vw(2-v-w))\), of ordered residue \(-1\). Cyclic permutations preserve the sign. Inversion interchanges ends and negates the torus volume, and the cone orientation also changes sign. Thus
\[
 R_\lambda^2 e_0(0)=-6e_\Delta,\qquad
 (\nabla_D^2e_0)(0)=-\tfrac32 e_\Delta .
\]
The constant cochain survives in limiting cohomology by the weight-zero row of the logarithmic weight spectral sequence \cite{Steen}. This proves independence at zero as well. Independence persists everywhere since the determinant is horizontal, and vanishing at a regular point forces vanishing of its Taylor expansion by the differential equation.
\end{proof}

\begin{lemma}\label{incidencetransport}
For \(v_p(\ell)=1\) one has \(e_2(\ell)=\iota e_\Delta\), with the same incidence normalization as in Proposition~\ref{nearby}.
\end{lemma}
\begin{proof}
On the cover of \(T\) by the component tubes take the constant two-cochain evaluating to one on the oriented suspension. Its relative class is horizontal, since it has a closed lift to the absolute complex. On the central fibre this same class comes from the constants in the strata resolution used above. Indeed the tube with index \(i\) on that fibre contains the entire component with index \(i\), and the corresponding inclusions on intersections give the comparison of the two alternating resolutions. Thus its value there is \(e_\Delta\). A horizontal section with given value at zero is unique by the invertibility of \(n+R_\lambda\) for \(n\ge1\), so the relative class is \(e_2\).

On restriction to the proper semistable model at \(\ell\) the cover becomes precisely the cover by tubes of its components. The comparison of \v{C}ech spectral sequences in \cite[Section~6.5 and Proposition~7.2]{GK} identifies the top incidence term with the image of the row of constants in Hyodo--Kato cohomology. All strata are geometrically connected when indexed by their individual components. In total degree two this last \v{C}ech step is a subspace, and Frobenius acts on its constants by one. Hence it is the weight-zero line. The degree-zero comparison on each stratum sends one to one and preserves the order of the indices. This gives the asserted normalization, independently of the choice of uniformizer.
\end{proof}

\begin{theorem}\label{fullvector}
The analytic section of \(\mathcal H\) induced by the family lift on the tube is
\begin{equation}\label{vector}
 C=32D^2E\,e_0-32DE\,e_1-(14\mathcal L+48E)e_2.
\end{equation}
At every \(\lambda=\ell\) of Theorem~\ref{smoothmain} it is the entire coordinate \(c_*\) of the alternating lift. In particular the difference from twice the normalized incidence vector of Proposition~\ref{nearby} has entries \(32D^2E,-32DE,-48E\). In the logarithmic extension its value at zero is \(-14\mathcal L e_\Delta\).
\end{theorem}
\begin{proof}
Project \(P\) of Lemma~\ref{functor} to relative logarithmic cohomology. This is defined on the quotient by \(F^3\) because the relative logarithmic complex stops in degree two. The edge map to the direct image gives the desired analytic section \(C\). In the sequence defining the Gauss--Manin connection, a lift to the absolute complex has differential \(-d\log x\wedge d\log y\wedge d\log z\). Hence
\[
 \nabla C=-[\Omega_t]\,dt,\qquad \nabla_D C=32g\,e_0
\]
by \(g=-G(\xi_D)D\xi_D\). The first identity can be checked on the smooth torus by the residue formula, since both sides are induced by regular top forms there and extend to the smooth proper fibres. It then extends as an identity with logarithmic coefficients.

To evaluate \(C(0)\), use the strata resolution of Lemma~\ref{resconn}. On a stratum \(D_I\), the map from ordinary forms to the restricted relative logarithmic complex factors through ordinary forms on \(D_I\). Indeed \(ds_i=s_i\,d\log s_i\) vanishes there for \(i\in I\). These maps commute with restrictions. Consequently the value at zero is the image of the class in Lemma~\ref{functor}(iii) under the inclusion of constant incidence cochains, as asserted.

Differentiating \eqref{vector} now gives the required connection equation since \(D^3E=g\) and \(\nabla_D e_1=-3e_2/2\). The constant is correct. A horizontal difference with value zero at the origin is zero, as \(n+R_\lambda\) is invertible for every integer \(n>0\) in the Taylor recursion. Analytic continuation on the disc proves the formula. Lemma~\ref{functor}(ii) identifies the fibre value and Lemma~\ref{incidencetransport} identifies the constant summand.
\end{proof}

\begin{corollary}\label{tangent}
In the frame of Lemma~\ref{resconn} let \(U\) be the constant matrix of \(\nabla_D-D\). For any branch of the logarithm the column \(c(q)\) of \eqref{vector} satisfies
\[
 \lim_{\lambda\to0,\ \lambda\in\Qp^\times}
 \exp(U\log q)c(q)=(0,0,-14\mathcal L)^{\rm tr}.
\]
This limit is unchanged by a constant rescaling of the tangent.
\end{corollary}
\begin{proof}
The exponential converts to flat coordinates. It has degree at most two in the logarithm and fixes the last basis vector. The other terms in \eqref{vector} are \(O(q)\). On \(\Qp^\times\) the logarithm is bounded in \(p\)-adic norm for every fixed choice of \(\log p\), since \(v_p(q)\) is an integer. This proves the limit, including the assertion after adding a constant to the logarithm.
\end{proof}

The limit is a statement about the analytic continuation of the family coordinate. The set \(v_p(\lambda)=1\) itself does not approach zero. The derivation does not require a motivic specialization functor at a tangential base point.

\begin{corollary}\label{regen}
Let \(a(q)\) be the coefficient column of \eqref{Domb} in the displayed order, and \(c(q)\) the column in \eqref{vector}. Put
\[
 P_p=\operatorname{diag}(p^{-1},p^{-2},p^{-3}),\qquad
 S=\operatorname{diag}(8/3,4/3,-2).
\]
The three entries can be recovered from the ordinary expansion by
\[
 c(q)=(1-P_p)^{-1}S a(0)+
       \sum_{j\ge0} P_p^j S\big(a(q^{p^j})-a(0)\big).
\]
\end{corollary}
\begin{proof}
The two formulas give \(c(q)-P_p c(q^p)=S a(q)\) since \(DV=pVD\). The constant solves the algebraic equation separately. The remaining terms converge by the growth of \(p^j v_p(q)\), and telescoping proves the claim.
\end{proof}

This is a comparison in specified coordinates. In particular \(P_p\) in this identity acts on series under a change of parameter. The argument does not assume that the comparison of modular models extends over the cusp.

\section{The physical threshold and the companion error}\label{threshold}
The last coefficient of \eqref{vector}, with the field constant \(\mathcal L\) replaced by \(\zeta(3)\), is the germ \(-2I(64\xi_D)/G(\xi_D)\). This is an identity of series after replacement of one constant. There is a real effect of the cancellation between its two terms. The physical cut starts at \(16\), while the first singular point of the homogeneous period occurs at \(4\). We quantify the resulting separation. For the relation between the two threshold densities and the four-particle cut see \cite{PG17,PG26}. Throughout we use the two-dimensional integral of Section~\ref{coleman} with all four masses equal to one. For the broader case of three equal masses and an independent fourth mass see \cite{Duhr}.

\begin{proposition}\label{thresholdprop}
For \(\epsilon\downarrow0\), the upper boundary value satisfies
\[
 \operatorname{Im}I(16+\epsilon+i0)
      =\frac{\pi^2}{2}\sqrt\epsilon+O(\epsilon^{3/2}).
\]
The Taylor coefficients give the positive error
\begin{equation}\label{ratio}
 0<\frac{7\zeta(3)}{24}-\frac{W_n}{D_n}
 =\frac{\pi^3}{48}\,4^{-n}
   \left(1-\frac{3}{4n}+O(n^{-2})\right)
 \quad(n\to\infty).
\end{equation}
In particular the error admits the following bounds for every \(n\ge0\):
\[
 \frac{7\zeta(3)}{24}-\frac{W_n}{D_n}
 \ \le\ \frac{7\zeta(3)}{24}\frac{4^n}{D_n},\qquad
 \left|I(t)-\sum_{j=0}^{n}[t^j]I(t)\,t^j\right|
 \le 7\zeta(3)\frac{(|t|/16)^{n+1}}{1-|t|/16}
 \quad(|t|<16).
\]
\end{proposition}
\begin{proof}
Use logarithmic coordinates \(u_i\) and \(u_0=0\). Write
\[
 \Phi(u)=\Big(\sum_{j=0}^3e^{u_j}\Big)
             \Big(\sum_{j=0}^3e^{-u_j}\Big),\qquad
 B=4\,\mathrm{Id}_3-\mathbf1\mathbf1^{\rm tr}.
\]
The phase is proper, has unique minimum \(16\) at zero, and
\[
 \Phi(u)=16+u^{\rm tr}Bu+\tfrac1{12}\sum_{i<j}(u_i-u_j)^4
            +O(|u|^6),\qquad \det B=16.
\]
By the analytic Morse lemma the pushforward of \(du\) by \(\Phi\) has density near threshold equal to
\((2\pi/\sqrt{\det B})\sqrt\epsilon+O(\epsilon^{3/2})\). Indeed spherical integration of the Jacobian kills its odd part. The integral is the Stieltjes transform with kernel \(1/(s-t)\), so the upper imaginary part is \(\pi\) times this density by the Poisson kernel. The Taylor moments and the constant term description of the Domb numbers give
\begin{align*}
 7\zeta(3)D_n-24W_n &=64^n\int_{\R^3}\Phi(u)^{-n-1}\,du,\\
 D_n&=(2\pi)^{-3}\int_{[-\pi,\pi]^3}\Phi(iu)^n\,du .
\end{align*}
For the second identity expand both powers and pair equal multinomial indices. The first immediately gives positivity and the two bounds by \(\Phi\ge16\).

In both integrals make the local substitution \(u=4B^{-1/2}y/\sqrt n\). The leading Gaussian is \(e^{-|y|^2}\). Put \(Q=|y|^2\), \(v=B^{-1/2}y,\ v_0=0\), and \(T_4=(16/12)\sum_{i<j}(v_i-v_j)^4\). The coefficients at \(1/n\) in the exponential corrections are respectively
\[
 -Q-T_4+Q^2/2,\qquad T_4-Q^2/2.
\]
These expansions can be integrated with remainder \(O(n^{-2})\) after extracting the leading factor. On \(|y|\le n^{1/12}\) Taylor's remainder is bounded by \(n^{-2}\) times a fixed polynomial against a Gaussian. The rest of the fixed neighbourhood has a Gaussian tail. Outside that neighbourhood the real integral is bounded using integrability of \(\Phi^{-1}\) and a strict gap above \(16\), and the compact integral has a strict gap below its unique maximum \(16\).

For the normalized Gaussian, \(Q,Q^2\) have means \(3/2,15/4\). Since \(B^{-1}=(\mathrm{Id}_3+\mathbf1\mathbf1^{\rm tr})/4\), every difference \(v_i-v_j\) has variance \(1/4\), so \(T_4\) has mean \(3/2\). We obtain
\begin{align*}
 7\zeta(3)D_n-24W_n&=\pi^{3/2}4^nn^{-3/2}(1-9/(8n)+O(n^{-2})),\\
 D_n&=2\pi^{-3/2}16^nn^{-3/2}(1-3/(8n)+O(n^{-2})).
\end{align*}
Division proves \eqref{ratio}.
\end{proof}

\section{Finite pairings at level eight}\label{eight}
The Eisenstein method has another application involving neither the central degeneration nor its modular correspondence. We determine which part of a syntomic Eisenstein regulator enters two related truncations. Put
\[
 H(N)=\sum_{n<N}\frac{\binom{2n}{n}^4}{256^n},\qquad
 E(N)=\sum_{n<N} A_n\frac{P_n(3)}{4^n},\qquad
 A_n=\sum_{k=0}^n\binom nk^2\binom{2k}n^2 ,
\]
where \(P_n\) is the Legendre polynomial with \(P_n(1)=1\), and all sums start at zero. Here \(E(N)\) denotes a finite sum, distinct from the Eichler integral \(E(q)\). The walks associated with the two finite sums are studied in \cite{PG25}. For \(s\ge1\) define
\[
 \Delta_s=H(p^s)E(p^{s-1})-E(p^s)H(p^{s-1}).
\]
A question about the arithmetic meaning of \(\Delta_2/p^8\) is whether the point value \(L_3\) of an Eisenstein regulator can account for this scalar. The following formula isolates a different contribution, from its nonconstant expansion.

Use the classical theta constants \(F=\theta_3(4\tau)^2\), \(z=\theta_2(4\tau)^2/F\), with nome \(e^{\pi i\tau}\) for theta functions. Set
\[
 \begin{array}{c|ccc}
 j&t_j&\Theta_j&r_j=\ord_q(t_j)\\ \hline
 i&-z^2/(16(1-z^2)^2)&(1-z^2)F^2&2\\
 e&\eta_1^8\eta_8^8/(\eta_2^8\eta_4^8)&
      \eta_2^6\eta_4^6/(\eta_1^4\eta_8^4)&1
 \end{array}
\]
and \(M_j=\Theta_j(Dt_j)/(r_jt_j)\). Denote constant term by \(\operatorname{CT}_q\). Define the Laurent series
\[
 B_{N,i}=\sum_{n<N}\binom{2n}{n}(256t_i)^{-n},
 \qquad B_{N,e}=\sum_{n<N}P_n(3)(4t_e)^{-n}.
\]

\begin{proposition}\label{eightreg}
Both \(M_j\) are Eisenstein forms \(\sum_{d\mid8} b_{j,d}\Gg_4(q^d)\), with rows in divisor order
\[
 b_i=(0,16,-288,512),\qquad b_e=(-4,4,-16,256).
\]
There are level-eight syntomic Eisenstein representatives \(\alpha_j\) as in Theorem~\ref{negativeformula}. Their \(u^2\)-constants are \(-3L_3/2,-13L_3/4\), respectively. With \(\mathcal A_j=[\omega^2]\alpha_j\) one has, for every \(s\ge0\),
\begin{equation}\label{finitecuts}
 \begin{split}
 H(p^s)&=\operatorname{CT}_q B_{p^s,i}
       \Big(1+\sum_{a=0}^{s-1}V^a D\mathcal A_i\Big),\\
 E(p^s)&=\operatorname{CT}_q B_{p^s,e}
       \Big(1+\sum_{a=0}^{s-1}V^a D\mathcal A_e\Big).
 \end{split}
\end{equation}
\end{proposition}
\begin{proof}
The series in \(t_e\) for \(\Theta_e\) has coefficients \(A_n\) by Cooper's parametrization as recorded in \cite[(2.5)--(2.8)]{Shv8}. For the first row put \(x=z^2\). The elliptic integral identity gives \(F={}_2F_1(1/2,1/2;1;x)\). Pfaff's identity followed by the quadratic transformation and Clausen's square identity gives
\[
 (1-x)F^2={}_2F_1(\tfrac12,\tfrac12;1;x/(x-1))^2
   ={}_3F_2(\tfrac12,\tfrac12,\tfrac12;1,1;-4x/(1-x)^2).
\]
Thus the \(t_i\)-coefficients are \(\binom{2n}n^3\). The derivative of the classical elliptic modular function gives \(Dz=z(1-z^2)F^2\), whence \(M_i=F^4-(zF)^4\). The products
\[
 F=\eta_4^{10}/(\eta_2^4\eta_8^4),\qquad zF=4\eta_8^4/\eta_4^2
\]
show that both fourth powers are holomorphic of weight four on \(\Gamma_0(8)\) by the eta quotient criterion. The second form is holomorphic there since \(\Theta_e\) is of weight two and \(t_e\) is a modular unit. In degrees zero to four the coefficients are
\[
 (1,0,16,0,-144),\qquad (1,-4,-32,-112,-272).
\]
They agree with the indicated Eisenstein sums. The index of \(\Gamma_0(8)\) is twelve, so the valence bound is four.

The level-six construction of Section~\ref{modular} applies with all nonzero eight-torsion points, giving the factor \(8^{-2}-1\), and cyclic subgroups of orders \(2,4,8\). The proof of Theorem~\ref{negativeformula} then applies verbatim with \(d\mid8\) since \(p\ge5\). Summing \(b_{j,d}/d^3\) gives the two constants. For either row,
\[
 \operatorname{CT}_q t_j^{-n}M_j=[t_j^n]\Theta_j.
\]
This is the residue change of variable for \(dt_j/t_j\), including the ramification factor \(r_j\). Finally \(D\mathcal A_j=M_j-VM_j\) by the connection. Telescoping leaves \(V^s(M_j-1)\), of order \(r_jp^s\), which has zero pairing with a series of pole order \(r_j(p^s-1)\).
\end{proof}

\begin{corollary}\label{commonf}
Let \(f_8=\eta_2^4\eta_4^4\). For \(j=i,e\) the series
\(S_j=M_j/f_8\) has leading term \(q^{-1}\), and
\[
 S_i^2=64-1/t_i,\qquad S_e^2=16-24/t_e+1/t_e^2 .
\]
The two functionals in \eqref{finitecuts} therefore satisfy
\[
 H(p^s)\equiv E(p^s)\equiv [q^{p^s}]f_8\pmod p .
\]
\end{corollary}
\begin{proof}
The eta criterion gives \(f_8\) of weight four with simple zeros at the four cusps. For the first square one can substitute \(S_i=4(1+z^2)/z\) directly, using \(F^2(1-z^2)=\theta_4(4\tau)^4\) and the theta products. For the second, \(t_e\) has simple zeros at infinity and zero and simple poles at the other two cusps by the eta order formula. Thus \(f_8^2(16-24/t_e+1/t_e^2)\) is holomorphic of weight eight. Its coefficients through the valence bound eight agree with those of \(M_e^2\), namely
\[
 (1,-8,-48,32,1376,8336,32192,97600,251360).
\]

In the variable \(X=1/t_j\), \(B_{N,j}\) truncates \(R_j(X)^{-1/2}\) at degree \(N-1\), where
\(R_i=1-X/64\) and \(R_e=1-3X/2+X^2/16\). For \(N=p^s\) the polynomial \(R_j^{(N-1)/2}\) has degree at most \(N-1\) and agrees with this truncation modulo \(p\), by \(R_j(X)^N\equiv R_j(X^N)\). Indeed, \(R_j^{(N-1)/2}=R_j^{-1/2}\sqrt{R_j^N}\) and the second factor is \(1+O(X^N)\) modulo \(p\). The constant scalings \(S_j^2/R_j=64,16\) are squares of units, so
\[
 B_{N,j}M_j\equiv S_j^N f_8\equiv S_j(q^N) f_8\pmod p.
\]
Since \(f_8\) has zero constant, only the simple polar term contributes to the constant term.
\end{proof}

The formula exhibits the common cusp form after reduction, although the original regulator inputs are Eisenstein. For instance \(\Delta_2/p^8\) is the determinant of the two columns of \eqref{finitecuts} at \(s=2,1\), divided by \(p^8\). This is a finite coefficient formula in the chosen Tate frame. Only terms through degree \(2(p^2-1)\) are needed. The two field constants disappear under differentiation. To obtain a motivic description of the coefficient maps themselves we use all four cusps.

\section{The two cuts as motivic boundary maps}\label{cusps}
A finite Fourier functional need not come from a motivic map. In our case the obstruction to representing its principal part by a weakly holomorphic form is one dimensional. We remove this obstruction before evaluating either Eisenstein class. The resulting four rational coefficients depend on the cut kernel alone. The construction works with any Eisenstein input of weight four and trivial character at level eight.

\subsection{A principal part on the modular curve}
Use the cusps \(\infty,0,1/2,1/4\), with widths \(1,8,2,1\). If \(m\) is a modular form, \(m[c]\) denotes its constant coefficient in the chart given by an integral matrix of determinant one carrying infinity to \(c\). Use the ordinary weight slash operator, and the corresponding local parameter \(q^{1/w_c}\). For a Laurent polynomial \(B=\sum_{n\le0}b_nq^n\) put
\[
 U_3 B=\sum b_{3n}q^n,\qquad
 B^\sharp=\frac{B(q^3)+27 U_3 B+4B}{32}.
\]
Write \(\operatorname{pp}_{\le0}\) for truncation to powers at most zero. In applications \(B=\operatorname{pp}_{\le0}B_{N,j}\).

\begin{lemma}\label{haupt}
For \(m\in M_4(\Gamma_0(8))\) put \(P=(T_3+4)/32\). Then
\[
 \operatorname{CT}_q B\,P m
   =\operatorname{CT}_q B^\sharp m
   =\sum_{c}\lambda_c(B)\,m[c].
\]
Here \(P\) projects onto the span of the four old Eisenstein series, killing \(f_8\). The following formulas for \(\lambda\) use only the coordinate \(z\) of Section~\ref{eight}. Write
\[
 b(z)=B^\sharp\frac{Dz}{1-z^2},\qquad
 k(z)=\sum_{r<0}[z^r]b(z)\,z^r .
\]
Then
\begin{equation}\label{lambdas}
 \begin{split}
 \lambda_\infty&=[z]b(z),\qquad
 \lambda_{1/4}=-[z^{-1}]k(z),\\
 \lambda_0&=128\,k(1),\qquad
 \lambda_{1/2}=-8\,k(-1).
 \end{split}
\end{equation}
In particular all four coefficients belong to \(\Z[1/2]\) for \(B\) over this ring.
\end{lemma}
\begin{proof}
The form \(f_8=q-4q^3+\cdots\) has no zeros off the cusps and vanishes simply at each cusp. Division by it shows that it spans the cusp space. The constants of the four \(E_4(q^d)\) at the cusps of denominator \(a=1,2,4,8\) are \((\gcd(a,d)/d)^4\), by upper triangular reduction of the matrix defining the chart after scaling by \(d\). Their matrix is invertible by subtracting consecutive rows, with diagonal differences \(1-2^{-4}\). This gives a basis modulo cusp forms. Each of the four forms has \(T_3\)-eigenvalue \(28\). This proves the projector assertion, and the first identity follows from \(T_3=U_3+27V_3\) on expansions, with \(V_3 q^n=q^{3n}\).

The eta quotient \(z=4\eta_2^4\eta_8^8/\eta_4^{12}\) has a simple zero at infinity and a unique pole, simple at \(1/4\), by the eta order formula. It is a coordinate on the compact modular curve. The other two cusp values are \(1,-1\), respectively, by the theta transformation at zero and \(z(\tau+1/2)=-z(\tau)\). We have
\[
 [z^0]b(z)=\operatorname{CT}_q B^\sharp\frac{(Dz)^2}{z(1-z^2)}
        =4\operatorname{CT}_q B^\sharp f_8=0
\]
by the theta identities in Corollary~\ref{commonf}. Thus
\[
 L=\frac{1-z^2}{Dz}\,k(z)
\]
is of weight \(-2\) with the same strictly negative powers as \(B^\sharp\), and \([q^0](B^\sharp-L)=[z]b\). It is regular elsewhere. Indeed \(z\) is a coordinate and the group has no elliptic points. At the two finite nonzero values \(z_c=\pm1\), differentiation in the cusp chart gives \(L[c]=-2w_c z_c k(z_c)\). At the pole of \(z\) we have \(L[1/4]=[z^{-1}]k\). Apply the residue theorem to \(L m\,d\log q\). The three other residues are \(w_cL[c]m[c]\), proving \eqref{lambdas}. Finally \(z=4q+O(q^2)\) and its inverse are integral away from two, as are all substitutions and projections in these formulas.
\end{proof}

\subsection{Localization on the universal elliptic square}
Let \(P_8\) be the universal elliptic square on a component of full level eight over \(K_8=\Q(\zeta_8)\). Above each cusp \(c\) choose the full-level cusp given by the same integral matrix. Use the identity component of the Néron model of each elliptic factor. The product over the added cusp is \(\Gm^2\). For \(Z\in H^3_{\M}(P_8,\Q(3))\) define
\[
 \partial_c Z=\tfrac18\,
 \partial_{z_2=0}\partial_{z_1=0}\partial_{q^{1/8}=0} Z
       \in H^0_{\M}(K_8,\Q(0))=\Q .
\]
The successive maps are localization at the cusp, then at zero in each torus factor, using coordinates for the two copies of the multiplicative group. The boundary convention sends a leading uniformizer in a unit symbol to \(+1\) in degree zero. Orient the two coordinates by the ordered Tate differentials. This is the normalized version of the motivic residue used in \cite[Sections~1.3--1.4]{BK}. The factor \(1/8\) accounts for the full-level parameter. There is no further width in \(\partial_c\).

If \(Z\) has de Rham form \(m\,\omega^2d\log q\) in the conventions of Section~\ref{modular}, then \(\partial_c Z=m[c]\). Indeed the de Rham residue on the identity component is \(8m[c]\,d\log z_1\wedge d\log z_2\). Moving the base differential to the front costs two interchanges. The two further residues give \(8m[c]\). Localization commutes with realization, and realization is injective on the rational degree-zero target. This also explains why evaluating only the constants at the four cusps loses precisely the cuspidal direction on forms.

\begin{theorem}\label{motcut}
Let \(\mathfrak e_j=\mathfrak e(M_j)\) be the two level-eight motivic Eisenstein classes, and put
\[
 \Lambda_{N,j}=\sum_{c}\lambda_c(\operatorname{pp}_{\le0} B_{N,j})\,\partial_c .
\]
Then, in motivic cohomology of the point, for every \(N\ge1\),
\[
 \Lambda_{N,i}(\mathfrak e_i)=H(N),\qquad
 \Lambda_{N,e}(\mathfrak e_e)=E(N).
\]
Moreover \(\Delta_s\) is the value on \(\mathfrak e_i\boxtimes\mathfrak e_e\) of the ordered difference
\[
 \Lambda_{p^s,i}\boxtimes\Lambda_{p^{s-1},e}
       -\Lambda_{p^{s-1},i}\boxtimes\Lambda_{p^s,e}.
\]
Here the operations on a product are the successive boundaries in the first threefold followed by those in the second.
\end{theorem}
\begin{proof}
The two input forms are fixed by \(P\) by Proposition~\ref{eightreg}. Lemma~\ref{haupt} therefore identifies each motivic value with the original constant term, which computes the cut by the change of variable in that proposition. The formula on the external product follows from compatibility of localization with exterior multiplication. The order of the two factors has been kept fixed throughout.
\end{proof}

In this construction the testing map is specified before either input is used. In particular its coefficients are independent of the constants of those inputs. On replacing an input by a class extending over all four cusps the result vanishes. The finite pairing uses the boundary of the Eisenstein class and cannot detect an interior extension of it.

\section{An order of correspondences and its quotient}\label{frobmotive}
The preceding localization is on a characteristic-zero open variety. To form the two limiting columns we use a second operation, on the good reduction of the compact Kuga--Sato threefold. The point-valued residues act as rational scalars there. We first describe the relevant order independently of any estimates for the cuts.

\subsection{The Frobenius order}
Fix \(p\ge5\) and put
\[
 A_p=[q^p]f_8,\quad Q_p(X)=X^2-A_pX+p^3,\quad
 K(p)=\Q[\pi],\quad Q_p(\pi)=0,\quad
 R_p=\Zp[\pi].
\]
We view the order \(R_p\) inside \(K(p)\otimes\Qp\). Here \(Q_p(X)\) denotes the Hecke polynomial. Its discriminant \(d=A_p^2-4p^3\) is strictly negative, by purity and the impossibility of equality for the integer \(A_p\). Denote the nontrivial involution of this imaginary quadratic field by a bar.

Let \(W\) be Scholl's smooth compactification of the full-level-eight universal elliptic square, taken over \(\Q\) with all arithmetic components. Apply the signed projector of \cite[Theorem~1.2.1]{Scholl}, followed by averaging over the upper triangular subgroup of \(\mathrm{GL}_2(\Z/8)\) in the convention of \cite[Section~4.2]{Scholl}. Denote the product by \(e\). The averaging subgroup normalizes the translation group and preserves the sign, so this is a Chow projector. All denominators of these averages are powers of two. By \cite[Section~4.2.1]{Scholl} the model is smooth and proper at \(p\), and the actions used in \(e\) extend there by their moduli description and the invariant blow-up centres. Write \(M_p=(W_{\F_p},e)\). Let \(\Phi\) be the projected Frobenius correspondence acting by pullback of the \(p\)-power endomorphism.

\begin{theorem}\label{order}
In numerical motives over \(\F_p\) with rational coefficients,
\[
 \operatorname{End}(M_p)=K(p),\qquad e\longleftrightarrow1,\quad
 \Phi\longleftrightarrow\pi .
\]
The rational span of \(e,\Phi\) in Chow correspondences maps isomorphically onto this vector space. In the crystalline realization, for any strongly divisible lattice \(L\) for the filtration of the characteristic-zero lift, the endomorphisms in \(K(p)\otimes\Qp\) carrying \(L\) into \(L\) form exactly \(R_p\). This last condition tests preservation of the lattice, without imposing preservation of the filtration.
\end{theorem}
\begin{proof}
On parabolic cohomology the averaging is the passage to level \(\Gamma_0(8)\) with trivial character. Indeed the determinants of the upper triangular matrices act transitively on the arithmetic components and the stabilizer on one component imposes \(\Gamma_0(8)\). The cusp space has dimension one by Lemma~\ref{haupt}. There are no oldforms, since at each proper divisor the valence bound in weight four is less than the number of cusps. The projected realization is concentrated in degree three, with Hodge types \((3,0),(0,3)\). Its Frobenius polynomial in both the crystalline and auxiliary étale realizations is \(Q_p\) by \cite[Theorems~1.2.1 and 1.2.4]{Scholl}. The crystalline range \(p\ge4\) suffices here.

The categorical trace pairing on \(e,\Phi\) is minus the matrix of ordinary traces of their products, since the degree is odd. Its determinant is \(d\ne0\), so both classes remain independent modulo numerical equivalence. To bound the dimension, take any finite collection independent modulo numerical equivalence. One can find complementary projected correspondences giving a nonsingular matrix of intersection numbers by the definition of numerical equivalence and cyclicity of trace. The same matrix in the auxiliary étale realization proves linear independence over the coefficient field. But correspondences defined over \(\F_p\) act through the centralizer of a two-dimensional operator with distinct eigenvalues, of dimension two. The same trace test shows that \(Q_p(\Phi)=0\) numerically. In the crystalline realization the centralizer has the same dimension and \(e,\Phi\) have the same nonsingular trace matrix. Any numerically trivial projected correspondence acts by zero there, since it commutes with Frobenius and pairs to zero with these two elements. This proves the first two assertions. It also makes the realization of this numerical algebra unambiguous here. We need no general realization functor on numerical motives.

Let \(\varphi\) denote crystalline Frobenius. The filtered module is weakly admissible, being the crystalline realization of the good reduction summand. Strongly divisible lattices exist by \cite[Théorème~3.2]{Laf}. Choose a basis \(h,v\) of \(L\) with \(h\) generating \(L\cap\Fil^3\). Then \(\varphi h/p^3,\varphi v\) are in \(L\) and form a basis by the determinant. Modulo \(p\) the operator has rank one. Pick a vector \(u\) outside both its kernel and its image modulo \(p\). Then \(u,\varphi u\) form a basis of \(L\). An element \(a+b\varphi\) preserves this lattice exactly when \(a,b\in\Zp\), by testing on \(u\) and using \(Q_p\). The proof also applies when the reduced polynomial has a double root.
\end{proof}

The integral assertion has a specified meaning. It concerns a lattice in an endomorphism algebra and gives the same answer for every strongly divisible \(L\). It asserts neither a quadratic relation modulo rational equivalence for \(\Phi\) nor an integral Tate conjecture.

\subsection{From boundary maps to endomorphisms}
For \(j=i,e\) put \(X_{s,j}=\Lambda_{p^s,j}(\mathfrak e_j)\), so that \(X_{0,j}=1\), and put \(X_{-1,j}=0\). Use \(H_s,E_s\) for the two columns. Set
\[
 v_{s,j}=X_{s,j}-\pi X_{s-1,j},\qquad
 z_{s,j}=\bar\pi^{-s}v_{s,j}\in K(p).
\]
Thus \(v_{s,j}\) comes from the explicit correspondence \(X_{s,j}e-X_{s-1,j}\Phi\) with coefficients obtained by localization. For \(z_{s,j}\) we divide in the numerical algebra. When referring to a Chow lift we always take the unique representative in the rational span of \(e,\Phi\). This convention avoids any use of an inverse in the Chow ring.

\begin{proposition}\label{finiteorder}
Unconditionally, in the ordered basis \(1,-\pi\) one has
\[
 \det(v_{s,i},v_{s,e})=\Delta_s,\qquad
 \det(z_{s,i},z_{s,e})=p^{-3s}\Delta_s .
\]
For \(s\ge1\) both determinants are strictly negative.
\end{proposition}
\begin{proof}
Multiplication by \(\bar\pi\) has matrix
\(\left(\begin{smallmatrix}A_p&-p^3\\1&0\end{smallmatrix}\right)\), giving the formulas. The summands of \(H(N)\) are positive and strictly decreasing. Those of \(E(N)\) are strictly increasing. Indeed \(A_{n+1}\ge4A_n\), by induction from \(A_1=4\) and the recurrence of \cite[Section~2]{Shv8},
\[
 (n+1)^3 A_{n+1}=(2n+1)(12n(n+1)+4)A_n-16n^3 A_{n-1}.
\]
Substituting \(4A_{n-1}\le A_n\) proves the next inequality. Also \(P_n(3)=\sum_{k=0}^n\binom nk^2 2^k\) is strictly increasing. Consequently the ratio of the partial sums \(H(N)/E(N)\) is strictly decreasing by weighted averaging. Apply this at \(p^{s-1}\) and \(p^s\).
\end{proof}

The height estimates and the two normalized columns are studied in \cite{PG19}. The relevant results are the three-term estimate for the hypergeometric row and the row \(\epsilon\) at \(m=1\), and the improved estimate for their difference, including the initial cut. In that notation \(a_p(8)=A_p\) and the two cuts are exactly the \(H(p^s)\) and \(E(p^s)\) of Section~\ref{eight}. We state the exact arithmetic input as a hypothesis here and give the deduction of the completed statements from it. A finite-height assertion using these bounds through height \(s\) needs only those finitely many tests. The congruence \(H_1\equiv A_p\bmod p^3\) is due to Kilbourn \cite{Kil}, and is one of the fourteen cases in \cite{LTYZ}. That result alone gives no estimate for the difference of the two columns.

\begin{hyp}\label{height}
Put \(\delta_s(X)=X_s-A_pX_{s-1}+p^3 X_{s-2}\) and \(D_s'=H_s-E_s\). Assume
\[
 \delta_s(X)\in p^{4s-1}\Zp\quad(X=H,E,\ s\ge1),\qquad
 D_1'\in p^5\Zp,\qquad \delta_s(D')\in p^{4s}\Zp\quad(s\ge2).
\]
\end{hyp}

\begin{theorem}\label{congmod}
Under Hypothesis~\ref{height} the correspondences \(z_{s,j}\) converge in the order of Theorem~\ref{order} to \(z_j\). The resulting module
\[
 \mathcal C_p= R_p/(\Zp z_i+\Zp z_e)
\]
is the cokernel of the two completed boundary constructions in the integral endomorphism lattice. It is cyclic and
\[
 \operatorname{Fitt}_0(\mathcal C_p)=(b_p),\qquad
 b_p=\lim_{s\to\infty}p^{-3s}\Delta_s\in p^2\Zp,\qquad
 b_p-p^{-3s}\Delta_s\in p^{s+1}\Zp\quad(s\ge2).
\]
In particular \(\mathcal C_p\) has a quotient of order \(p^3\) if and only if \(p^9\mid\Delta_2\) in \(\Zp\).
\end{theorem}
\begin{proof}
The identity \(v_{s,j}=\bar\pi v_{s-1,j}+\delta_s(X_j)\) gives
\[
 z_{s,j}=1+\sum_{r=1}^s p^{-3r}\delta_r(X_j)\pi^r .
\]
The coefficient at \(r\) has valuation at least \(r-1\), and for the difference it has valuation at least two at \(r=1\) and \(r\) for \(r\ge2\). In particular \(z_{s,i}-z_{s,e}\in p^2R_p\). Every positive power of \(\pi\) has constant coordinate divisible by \(p^3\), so either column is primitive. Extending one primitive column to a \(\Zp\)-basis reduces the presentation to a single relation given, up to a unit, by the determinant. This proves the cokernel statement, including its Fitting ideal by Proposition~\ref{finiteorder}. If \(b_p=0\), the cyclic quotient is free of rank one. Strict negativity of each finite determinant does not rule out this \(p\)-adic limit. The quotient here is additive. For precision, \(D_s'\in p^5\Zp\) by induction and
\[
 \Delta_s-p^3\Delta_{s-1}
       =\delta_s(D')E_{s-1}-\delta_s(E)D'_{s-1}.
\]
Division by \(p^{3s}\) gives an increment in \(p^s\Zp\) for \(s\ge2\), as required. In the Chow description convergence takes place in the two-generator \(\Zp\)-span inside the scalar extension of the rational Chow group. No topology on the full group of cycles is required.
\end{proof}

The two ingredients have distinct roles. Localization is motivic on the universal open square. The compact summand supplies the Frobenius algebra in which those scalars are combined. This construction does not assert that the Eisenstein classes have nonzero cuspidal projection or that a single regulator on the compact summand realizes the two limits.

\section{Ring class fields and the horizontal question}\label{ringclass}
At a fixed prime the order in Theorem~\ref{order} need not be maximal. This changes the conductor of the field in which the determinant is detected. First we give a finite test that does not require Hypothesis~\ref{height}. Then we identify the completed module and prove an independence result for the fields as the prime varies.

\subsection{The finite Artin symbol}
Write \(\mathcal O\) for the ring of integers of \(K(p)\), \(\mathcal O_{(p)}^{\wedge}=\mathcal O\otimes\Zp\), and
\[
 c_p=\mathbf1_{p\mid A_p},\qquad
 R_p=\Zp+p^{c_p}\mathcal O_{(p)}^{\wedge}.
\]
Indeed the discriminant \(d\) of \(1,\pi\) has \(p\)-valuation \(0,2,3\) according as \(v_p(A_p)=0,1,\ge2\). The maximal order has discriminant exponent zero or one at the odd prime \(p\), and discriminants change by the square of the index. For \(v_p(A_p)=1\) the factor \(A_p^2/p^2-4p\) is a unit, and for \(v_p(A_p)\ge2\) the factor \(A_p^2/p^3-4\) is a unit. In particular \(\pi\) generates a suborder of local index \(p\) at every nonordinary prime.

Let \(L_{p,n}\) be the ring class field of the order \(\Z+p^n\mathcal O\) in \(K(p)\), and write \(\operatorname{Art}_n((a))\) for the Artin symbol of the fractional ideal generated by \(a\in K(p)^\times\) prime to \(p\). Use the same reciprocity convention throughout. For a global \(a\) whose image belongs to \(1+pR_p\) in the completion, and \(n\ge c_p+1\), the criterion for a trivial symbol is
\begin{equation}\label{artcriterion}
 \operatorname{Art}_n((a))=1
 \quad\Longleftrightarrow\quad
 [\pi]a\in p^{n-c_p}\Zp ,
\end{equation}
where \([\pi]\) denotes the linear coefficient in \(1,\pi\). In fact the ring class Artin kernel \cite[Sections~3--4]{Lv} requires \(a\), up to a global unit, to be in \(\Zp^\times(1+p^n\mathcal O_{(p)}^{\wedge})\) at \(p\). A global unit which can occur here must be scalar modulo \(p\). Its quotient by its conjugate is then a root of unity of order prime to \(p\) congruent to one, hence one. Such a unit is \(\pm1\). The displayed criterion follows from the local order formula.

\begin{theorem}\label{finiteart}
Define the algebraic number
\[
 \beta_s=1+(v_{s,i}-v_{s,e})\overline{v_{s,e}}
           \in K(p)^\times\qquad(s\ge1).
\]
It is a unit above \(p\), congruent to one modulo \(pR_p\). The largest \(n\) for which its principal ideal has trivial symbol in \(L_{p,n}\) is precisely \(c_p+v_p(\Delta_s)\). In particular
\[
 p^9\mid\Delta_2
 \quad\Longleftrightarrow\quad
 \operatorname{Art}_{c_p+9}((\beta_2))=1 .
\]
\end{theorem}
\begin{proof}
The congruences modulo \(p\) of Corollary~\ref{commonf} give the unit assertion. For \(v=h-\pi k\), \(w=h'-\pi k'\), one has \([\pi](v\bar w)=hk'-kh'\). Thus \([\pi]\beta_s=\Delta_s\), nonzero by Proposition~\ref{finiteorder}. Apply \eqref{artcriterion} and nesting of the fields.
\end{proof}

In particular the principal ideal here is a specific ideal of a quadratic number field obtained from the boundary maps. Its symbol is tested on a ring class field, where principal ideals need not act trivially. This gives a finite Galois interpretation at every prime with no choice of an ordinary root.

\subsection{The completed quotient}
Let \(L_{p,\infty}=\bigcup_{n\ge1} L_{p,n}\) and
\[
 \mathcal T_p=\operatorname{Gal}(L_{p,\infty}/L_{p,c_p+1}).
\]
The class field description identifies this group with
\[
 \frac{1+pR_p}{1+p\Zp}\ \xrightarrow[\ \log\ ]{\ \sim\ }\
 \frac{pR_p}{p\Zp}\ \xrightarrow{\ [\pi]/p\ }\ \Zp .
\]
For clarity, at finite level \(n\) the relative kernel of ring class groups consists of the images of principal ideals generated by elements scalar and invertible modulo \(p^{c_p+1}\). Divide locally by a scalar unit and use approximation to identify this kernel with the quotient of \(1+pR_p\) by \((1+p\Zp)(1+p^n\mathcal O_{(p)}^{\wedge})\). The global units introduce no further kernel by the argument for \eqref{artcriterion}. The logarithm and exponential converge inversely on these groups since \(p\ge5\). Passing to the inverse limit gives the displayed description, with the sign chosen to send a global unit at \(p\) to the symbol of its principal ideal. In particular each transition above conductor exponent \(c_p+1\) has degree \(p\).

\begin{theorem}\label{completed}
Under Hypothesis~\ref{height} put
\[
 \gamma_s=1+(z_{s,i}-z_{s,e})\overline{z_{s,e}},\qquad
 \gamma=1+(z_i-z_e)\bar z_e.
\]
Then \(\gamma_s\in K(p)^\times\cap(1+p^2R_p)\) and the symbols of their principal ideals converge to the reciprocity image \(g_p\in\mathcal T_p\) of \(\gamma\). As a topological \(\Zp\)-module,
\[
          \mathcal C_p\simeq
      \mathcal T_p/\overline{\langle g_p^p\rangle}.
\]
For the quotient of order \(p^3\) the test reduces to
\[
 p^9\mid\Delta_2
    \quad\Longleftrightarrow\quad
 \operatorname{Art}_{c_p+3}((\gamma_2))=1 .
\]
The last assertion needs the height bounds only for \(s=1,2\).
\end{theorem}
\begin{proof}
The unit assertion and convergence follow from Theorem~\ref{congmod} and its proof. The identity \(\beta_s-1=p^{3s}(\gamma_s-1)\) gives \([\pi]\gamma_s=p^{-3s}\Delta_s\), hence \([\pi]\gamma=b_p\). For any \(a=1+r\) with \(r\in p^2R_p\),
\[
 [\pi]\log a=[\pi]a\,(1+O(p^2)).
\]
Indeed the factorization of \(r^k-\bar r^k\) gives a multiplier in \(p^{2k-2}R_p\) after extracting \(r-\bar r\). Division by \(k\) in the logarithm still leaves a factor \(p^2\) for \(k\ge2\). The formula includes the case of zero linear coefficient. In the indicated logarithmic coordinate \(g_p^p\) therefore generates the closed ideal \((b_p)\). The extra exponent \(p\) is required because the coordinate divides by \(p\). This proves the quotient formula by cyclicity. Finally apply \eqref{artcriterion} to \(\gamma_2\).
\end{proof}

The construction remains valid if \(z_e\) is a nonunit. Using conjugation in place of division keeps the two nonordinary directions in the order. In particular at \(p\mid A_p\) the test on \(\gamma_2\) takes place at conductor \(p^4\).

\subsection{Independent layers and their limitations}
We use the unconditional field test of Theorem~\ref{finiteart}. Put
\[
 B_p=L_{p,c_p+8},\quad F_p'=L_{p,c_p+9},\quad
 G_p=\operatorname{Gal}(F_p'/B_p).
\]
These are fields and groups indexed by \(p\), distinct from the field \(\F_p\) of \(p\) elements. Each \(G_p\) has order \(p\). The same argument works for any prescribed successive layers above \(c_p+1\).

\begin{theorem}\label{independent}
For any set \(\mathcal P\) of primes at least five, form the compositum \(B\) of the \(B_p\) in a fixed algebraic closure of \(\Q\). Restriction gives an isomorphism of profinite groups
\[
 \operatorname{Gal}\Big(B\prod_{p\in\mathcal P}F_p'\,\Big/B\Big)
      \ \xrightarrow{\ \sim\ }\ \prod_{p\in\mathcal P}G_p .
\]
Here products of fields denote composita. For finite \(\mathcal P\) any prescribed tuple is attained by primes of \(B\) of residue degree one, with natural density \(\prod_{p\in\mathcal P}p^{-1}\) among prime ideals of \(B\).
\end{theorem}
\begin{proof}
Fix \(p\). The extension \(F_p'/B_p\) is ramified at a place over \(p\) with ramification index \(p\). Indeed the relative kernel is generated, by the preceding local description, by the images of units at the places over \(p\). More precisely these are the principal units of depth \(c_p+8\), whose images already lie in the relative kernel. If \(p\) splits in \(K(p)\), conjugation exchanges the two local groups and acts by inversion on the ring class group. Indeed the product of an ideal prime to the conductor with its conjugate is generated by its rational norm, which is a scalar unit at \(p\). Thus the two images coincide, and their joint generation implies that each equals the relative group. In the nonsplit case there is just one place. Local reciprocity puts each such image in inertia, proving the ramification assertion. For \(q\ne p\) the field \(B_q\) is unramified over its quadratic field at \(p\) and hence tamely ramified over \(\Q\) there. Base change to \(B_p\) preserves tame ramification, as does finite composition. Thus \(F_p'\) has intersection exactly \(B_p\) with \(B\), since a finite subextension already occurs in a finite compositum. After adjoining \(B\) each degree remains the distinct prime \(p\). The extensions are Galois and linearly disjoint in each finite collection by coprimality of the degrees. Taking inverse limits proves the first assertion. The second follows from the Chebotarev density theorem, since the groups are abelian and prime ideals of higher residue degree have density zero.
\end{proof}

\begin{corollary}\label{global}
For all primes \(p\ge5\) simultaneously set
\[
 B(n)=\prod_p L_{p,c_p+n},\qquad D=\bigcup_{n\ge1}B(n).
\]
There is a unique \(\sigma_\beta\in\operatorname{Gal}(D/B(1))\) restricting in each tower to the symbols of \((\beta_2)\) for that prime. These symbols belong to the stated relative groups since \(v_p(\Delta_2)\ge1\) by Corollary~\ref{commonf}. Put \(D_\beta=D^{\overline{\langle\sigma_\beta\rangle}}\). Then
\begin{align*}
 \operatorname{Gal}(D_\beta/B(1))
    &\simeq\prod_p\Z/p^{v_p(\Delta_2)-1}\Z,\\
 \operatorname{Gal}\big((D_\beta\cap B(9))B(8)/B(8)\big)
    &\simeq\prod_{p^9\mid\Delta_2}\Z/p\Z .
\end{align*}
In these products \(\Delta_2\) is computed separately at each prime. In particular infinitude of exceptional primes is equivalent to infinite degree of the extension on the second line. This uses no height estimates.
\end{corollary}
\begin{proof}
Over \(B(1)\) the full towers are independent. Indeed any finite step of one tower over its first field has cyclic \(p\)-power degree, and its first degree-\(p\) subextension is wildly ramified as in Theorem~\ref{independent}. Thus its intersection with the compositum of the other first fields after base change is trivial over its own first field. Coprimality and passage to limits give \(\operatorname{Gal}(D/B(1))=\prod_p\mathcal T_p\). Theorem~\ref{finiteart} places the indicated symbols in the respective groups and determines their depths. By the Chinese remainder theorem the closed subgroup generated by their tuple is the product of the closed subgroups generated separately. In the logarithmic coordinates these are \(p^{v_p(\Delta_2)-1}\Zp\). This proves the first identity. Intersecting with \(B(9)\) truncates each exponent at eight. Composing with \(B(8)\) over \(B(8)\) then keeps only the last layer above exponent seven. This proves the second identity.
\end{proof}

The fixed-field criterion differs from a statement about typical automorphisms. On any \(\mathcal P\) where \(p^8\mid\Delta_2\) the element \(r_p=\operatorname{Art}_{c_p+9}((\beta_2))\) belongs to \(G_p\). Suppose \(\sum_{p\in\mathcal P}1/p=\infty\). For Haar-almost every automorphism \(\sigma\) of the compositum over \(B\),
\[
             \sigma|_{F_p'}=r_p
       \quad\text{for infinitely many }p\in\mathcal P .
\]
Indeed the events are independent by Theorem~\ref{independent} and each has measure \(1/p\). Alternatively the probability of avoiding all matches in any infinite tail is the product of \(1-1/p\), hence zero. This applies to every deterministic choice of targets in these groups. The arithmetic question asks for matches at the specific automorphism \(\sigma=1\). A singleton has Haar measure zero. Even full independence of the fields cannot settle the question for that element, since one could replace each target by a nonidentity element while preserving the same measure statement.

\section{Scope of the comparison}
The central calculation uses the failure of a componentwise trivialization to glue. In the modular calculation compatibility with monodromy kills the kernel of a boundary map on the family. On a single smooth K3 surface the degree-two cohomology generally survives, and Lemma~\ref{inject} cannot simply be applied there. Asakura's calculation \cite[Theorem~5.5]{As} of the regulator of the higher Ross symbol uses the hypergeometric schemes \(\prod_{j=0}^d(1-x_j^{n_j})=t\), a unit-root pairing and a Frobenius lift adapted to an ordinary point. An identification of symbols and Frobenius data would be needed to use that formula directly for the three-banana pencil.

For a lift from Proposition~\ref{lift}, pullback of its central restriction to the weight-zero line and evaluation of the regulator on \(X_{-\ell^2}\) give distinct classes. The obstruction detected by \(\rho_d\) tends to zero as an analytic germ with \(t\), but is nonzero at every parameter in Theorem~\ref{smoothmain}. The monodromy coordinate vanishes exactly. For the canonical alternating lift, Proposition~\ref{absolute} identifies the full class at points of the common smooth base with an Eisenstein class. Theorem~\ref{fullvector} computes the remaining coordinates directly from the total space. Its tangential limit uses logarithmic de Rham transport. We do not identify a motivic nearby-cycle class in a category of logarithmic motives. The congruence for normalized differences of \(W_{p^s}\) in \cite{PG18} concerns their first digit. The formulas here do not identify a limit of those differences with the field regulator.

\section{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935161}{10.5281/zenodo.25935161}. The archive README lists the scripts and gives the commands for reproducing the checks.

The accompanying file \texttt{certificates.py} runs with \texttt{python certificates.py} in Python 3.9 or later, using the standard library with assertions enabled. It verifies the incidence matrices over \(\Q\) of the suspended triangle, the signs and logarithmic increments of the six arcs, and the Fourier evaluation by a separate convergent series with an explicit bound. These tests check the combinatorics and scales. The assertions about descent and regulators use the arguments above.

For the model it checks all fourteen character bases at the toric boundary. It also forms the intersection matrix of the twenty boundary curves and verifies the Gram matrix of the two orbit sums used in Proposition~\ref{alternating}.

An independent finite check of \eqref{integralproduct} uses \(F_n=[X^n]\mathcal U_{\rm mult}(64X)\). Starting with \(F_0=1\), differentiate the exponential and apply Proposition~\ref{primitive} to get
\[
 (n+1)F_{n+1}=-32\sum_{i=0}^nD_iF_{n-i}.
\]
The first coefficients are \(1,-32,448,-3712,20480,-81280,234752\). Substituting \(\xi_D(q)\) into this series and comparing with the product gives equality through degree \(50\) in an exact integer check. For a truncation through degree \(N\) retain only \(d\le N\) and expand each \((1\pm q^d)^e\) by the generalized binomial coefficients through index \(\lfloor N/d\rfloor\). This check is separate from the accompanying script.

For an independent check of the smooth calculation put \(m_n=[t^n]J'(t)\). The square root in Proposition~\ref{primitive} gives
\[
 m_n=\sum_{h=0}^{n}(-1)^h\binom nh\binom{2n-h}n C_{2n-h},\qquad
 C_j=[v^jw^j]\frac{((1-v)(1-w))^j}{(2-v-w)^{j+1}} .
\]
Indeed the coefficient before taking the residue is
\((1-k)^{-2n-1}\sum_{a=0}^n\binom na^2 k^a\)
times \(d\log x\wedge d\log y\). Expand the polynomial in \(1-k\) and apply Vandermonde's identity. Substitution \(v=2r/(1+r)\), \(w=2s/(1+s)\) in the diagonal residue gives
\[
 C_j=2^{-3j-1}\sum_{a=0}^{\lfloor j/2\rfloor}
            \binom ja^2\binom{2j-2a}{j}.
\]
The script compares \(m_n\) with the binomial Domb formula through \(n=54\), verifies the modular identity for \(J\) through degree \(55\), and checks the valuation at \(\ell=p,2p\) to precision \(p^{14}\) for all primes from \(5\) to \(31\).

The same file checks the eta expansions of \eqref{hmod}, \(g=-G(\xi_D)D\xi_D\) and \(W(\xi_D)=-G(\xi_D)E\) in degrees zero through \(54\), the Fricke coefficients and the two rational constants of Theorem~\ref{modmain}. For
\[
 (p,j)=(5,1),(5,2),(7,1),(7,2),(11,1),(13,1),(17,1)
\]
it checks the first \(360\) positive indices in both rows of \eqref{negativez}. It tests the differential equation over \(\Q\) and the stabilized and unstabilized weight approximations modulo \(p^{j+1}\). The constant term test compares \(-(1-p^{k_j-1})B_{k_j}/k_j\) with
\[
 \frac23\sum_{\substack{1\le a<p^{j+1}\\p\nmid a}}(-1)^{a-1}a^{-3}
      \pmod {p^{j+1}},
\]
as justified in the proof of Corollary~\ref{tower}.

For \eqref{vector} the three derivative identities and the coefficient comparison of Corollary~\ref{regen} are tested through degree \(120\). For \eqref{ratio} the quantities
\[
 n\left(\frac{48\cdot4^n}{\pi^3}\left(\frac{7\zeta(3)}{24}-\frac{W_n}{D_n}\right)-1\right)
\]
are approximately \(-0.74197,-0.74594\) at \(n=80,160\), respectively. The calculation uses exact rational arithmetic before decimal conversion and \(299\) terms of the alternating binomial series for \(\zeta(3)\). Finally the level-eight code checks the two modular expansions and the two squares of Corollary~\ref{commonf} through degree \(96\), the two residue identities for \(0\le n\le48\), and the telescoping at heights one and two for \(p=5,7\). It gives
\[
 \Delta_2/5^8\equiv15\pmod{25}\quad(p=5),\qquad
 \Delta_2/7^8\equiv19\pmod{49}\quad(p=7).
\]

The program also checks all four cusp functionals in Lemma~\ref{haupt} on \(q^{-n}\) for \(0\le n\le32\) against each \(E_4(q^d)\) for \(d\mid8\). It uses the residue identity
\([z^{-k}]b=4\operatorname{CT}_q B^\sharp f_8 z^k\) for \(k\ge-1\).
For the nine primes from \(5\) to \(31\) it verifies Hypothesis~\ref{height} through height two and both Artin criteria at the last trivial level and the next one. The two last trivial conductor exponents are
\[
\begin{array}{c|rrrrrrrrr}
 p&5&7&11&13&17&19&23&29&31\\ \hline
 \beta_2&9&8&9&8&8&8&8&8&9\\
 \gamma_2&3&2&3&2&2&2&2&2&3
\end{array}
\]
The exponent at eleven includes the conductor correction \(c_{11}=1\), so only five and thirty-one pass the extra-digit test in this range.

For a second verification take \(\mathcal O=\Z[\omega]\) with trace \(t\) and norm \(u\) for \(\omega\). The local element, up to a scalar unit, is \(1+r\omega\bmod p^n\). The lattice on \(1+r\omega,p^n\omega\) is the preimage of the scalar multiples of that element modulo \(p^n\). Its norm form has coefficients
\[
        (1+tr+ur^2,\ p^n(t+2ur),\ p^{2n}u).
\]
It represents one precisely when that line contains a global unit with invertible scalar, the criterion for the trivial ring class. The code reduces the positive definite form by integral shears and swaps. For a reduced form \(|b|\le a\le c\), its minimum is \(a\), by comparison with \(a(x^2-|xy|+y^2)\).

\section{Open questions}
The residue comparisons distinguish three problems.
\begin{enumerate}[leftmargin=6mm]
\item Does the tangential limit of Corollary~\ref{tangent} lift to a motivic nearby-cycle identity compatible with the limiting filtration and the chosen orientation of the sphere?
\item Can the two sequences of boundary operations of Theorem~\ref{motcut} be obtained from a single geometric correspondence over a parameter space? Such a construction would have to account for the cut kernels and the passage from the open to the compact summand.
\item Are the ideals \((\beta_2)\) trivial under the Artin map to \(L_{p,c_p+9}\) for infinitely many primes \(p\)? The finite criterion does not depend on the height hypothesis. Equivalently, is the second extension of Corollary~\ref{global} infinite?
\end{enumerate}

\end{document}